\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,mathrsfs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={The Chebyshev-Monomial Oscillation Gap: Contact Geometry, Level Sets, and Gaussian Crossovers},pdfsubject={DOI: 10.5281/zenodo.23406545},pdfkeywords={Chebyshev polynomials; contact geometry; Gaussian asymptotics}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\CC}{\mathscr C}
\newcommand{\E}{\mathrm e}
\newcommand{\Argmax}{\operatorname{Argmax}}
\newcommand{\dd}{\mathrm d}
\title{The Chebyshev--Monomial Oscillation Gap:\\
Contact Geometry, Level Sets, and Gaussian Crossovers}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{15 October 2026}
\begin{document}
\maketitle
\noindent\textbf{DOI:} \href{https://doi.org/10.5281/zenodo.23406545}{10.5281/zenodo.23406545}.\par

\begin{abstract}
We study the uniform norm of a prescribed Chebyshev polynomial against a
monomial, $\|T_m-x^d\|_{\infty,[-1,1]}$, for integers $d\ge m\ge3$ of
matching parity.  The continuous contact surface
$\CC(p,q)=\max_{0\le\theta\le\pi/2}
|\cos^p\theta-\cos(q\theta)|$ separates the power of the envelope from
the oscillation frequency.  The global superunit maximum is carried by
one nondegenerate contact.  We use that contact to describe the
inverse exponent and frequency at every norm level above one, and to
obtain the exact induced Hessian.  A naturally defined threshold
$p_{\mathrm c}\in(1,2)$ separates a strictly concave frequency section
from one having exactly one simple inflection.  The integer ladder
has an additional first-wave stationary point precisely when
$d>m^2$; one first-wave monotonicity lemma explains this threshold
without separate numerical cutoffs.  Gaussian contact asymptotics admit finite-parameter
corrections, a sharp worst-case first-order constant, and a quartic
relative transition; inverse level curves
have an explicit further coefficient.  The mechanisms are analytic,
with no numerical or interval certificate entering any proof.
The diagonal case and the ladder polynomial are credited to earlier
CF companion manuscripts; classical polynomial approximation and
mod-Gaussian results account for the underlying square-root and
quartic scales.  Assertions of global mathematical priority are not
made here.
\end{abstract}

\section{The problem and its geometric mechanism}\label{sec:intro}
Let $T_m(\cos\theta)=\cos(m\theta)$ be the first-kind Chebyshev
polynomial.  For integers $d\ge m\ge3$ of the same parity, our
starting point is the \emph{fixed-polynomial} norm
\begin{equation}\label{eq:ladder}
 C_{d,m}=\max_{-1\le x\le1}|T_m(x)-x^d|.
\end{equation}
The polynomial $T_m$ is prescribed.  We do not choose an approximating
polynomial, nor do we claim a best-approximation property.  The
common parity makes the absolute difference even, so the substitution
$x=\cos\theta$, $0\le\theta\le\pi/2$, gives
\begin{equation}\label{eq:surface}
 C_{d,m}=\CC(d,m),\qquad
 \CC(p,q)=\max_{0\le\theta\le\pi/2}
   |\cos^p\theta-\cos(q\theta)|,\quad p,q>0.
\end{equation}
Here $\CC$ is a continuous-parameter extension of the integer ladder;
it is not asserted to be analytic at every parameter pair.

The equal-parity restriction excludes a simple endpoint degeneracy:
if $d$ and $m$ have opposite parity, evaluating at $x=-1$
already gives $\|T_m-x^d\|_\infty=2$.  For equal parity, the
identity $\cos^d\theta=\mathbb E\cos(S_d\theta)$ for a sum $S_d$
of $d$ independent symmetric signs gives a probabilistic reading of
the same fixed-polynomial gap.  We use it only to explain the
square-root scaling, not to claim a new central limit theorem.

There are two genuine obstacles.  The cosine oscillates more rapidly
as $q$ grows, so a global maximum might apparently occur on any of
its negative half-waves.  The amplitude $\cos^p\theta$, by contrast,
is nonnegative and decreases with $\theta$.  Translating a later
negative half-wave to the first therefore improves the amplitude
without changing the oscillation.  This observation reduces the
problem, whenever $q>2$, to
\begin{equation}\label{eq:H}
 H_{p,q}(s)=\cos^p(s/q)-\cos s,\qquad
             \frac\pi2\le s\le\pi,
\end{equation}
where $s=q\theta$ is the \emph{oscillation angle}.  The remaining
question is not where to search, but why there is \emph{only one}
maximum.  Comparing the two slopes in $H'_{p,q}$ will answer it:
a single ratio of their magnitudes has exactly one crossing of $1$.

For $q\le2$, the level $\CC=1$ is governed by a different, complementary
contact geometry.  A positive defect reaches one precisely when the
oscillating cosine touches the translated envelope
$\cos^p\theta-1$.  Solving the equality for the oscillation angle
produces a curve $N_p(\theta)$; the least slope of a ray from the
origin to that curve is the critical frequency $q_c(p)$.
Strict convexity makes the contact unique when $0<p<2$.  In this
way \emph{one-crossing} and \emph{one-tangency} are the two versions
of a single geometric theme: control the contact before estimating
its value.

The same oscillator reveals the large-$p$ limit.  If
$\beta=q/\sqrt p$ is fixed, then
$\cos^p(s/q)\to\exp[-s^2/(2\beta^2)]$.  Define the Gaussian
profile
\begin{equation}\label{eq:F}
 F(\beta)=\max_{\pi/2\le s\le\pi}
 \left\{\exp\left(-\frac{s^2}{2\beta^2}\right)-\cos s\right\},
 \qquad\beta>0.
\end{equation}
The first-half-wave argument also identifies this quantity with
$\sup_{u\ge0}|\cos(\beta u)-e^{-u^2/2}|$.
We obtain the location and curvature of its sole maximizer, then use
that curvature to transfer the expansion of $\log\cos$ to the
\emph{maximum value} itself.  The second correction of the logarithm
explains a finer, relative transition at $q\asymp p^{1/4}$.

The two scales have antecedents and are not claimed as new in
isolation.  Newman--Rivlin~\cite{NewmanRivlin1976} studied best
approximation of monomials, whereas Saibaba~\cite{Saibaba2021}
studied truncated Chebyshev expansions; both are different from
the fixed $T_m$ in~\eqref{eq:ladder}.  The fourth-order Gaussian
residue is familiar from mod-Gaussian convergence
\cite{MeliotNikeghbali2015}.  Our questions are the exact maximizer,
the global phase boundary, and the passage of these expansions through
a specified supremum norm.

The logical route is therefore reduction to the first negative lobe,
a reusable one-crossing lemma, the contact-angle phase boundary, and
finally the Gaussian and finite-parameter asymptotics.  An all-level contact law and a rank-one induced Hessian sharpen the
geometry, and a two-jet envelope explains the Gaussian correction.
The final sections return to the integer ladder and distinguish results
proved here from their companion-paper antecedents.  All claims of global uniformity concern the explicitly
stated domains, and publication-priority questions are separate from
proof validity.

\paragraph{Relation to companion papers and approximation theory.}
The diagonal $C_d=\CC(d,d)$, its unique critical point, sharp norm and
inflection in the \emph{diagonal} variable were established in the
companion profile paper~\cite{P01}.  We take these as prior results,
not as new theorems.  The Lucas polynomial encoding stationary points
of the integer ladder, including $L_{d,m}(0)=m^2-d$, appears in
\cite[Prop.~``A ladder observation'']{P09}; Section~\ref{sec:integer-ladder}
adds a first-wave \emph{root count} not supplied by that proposition.
The algebraic critical-value perspective is developed in
\cite{P03,P08}, while the probabilistic stability problem in
\cite{P13} is logically different from the scalar contact curvature.

Newman--Rivlin~\cite{NewmanRivlin1976} and
Saibaba~\cite{Saibaba2021} study optimally chosen or truncated
polynomial approximants to monomials.  These differ from the
\emph{prescribed} $T_m$ in our norm; they also show why the scale
$m\asymp\sqrt d$ cannot be claimed new.  Rational minimax
approximation has a separate history~\cite{NakatsukasaTrefethen2018}.
The fourth-order factor from $\log\cos$ shares the known
Rademacher/mod-Gaussian mechanism~\cite{MeliotNikeghbali2015}.
We establish contact, level and curvature geometry for the prescribed
Chebyshev gap, together with \emph{extremal-value} expansions.
These statements extend the cited diagonal and algebraic results
without claiming priority over the broader approximation literature.

\paragraph{Proof mechanism.}
An oscillating cosine and a decreasing nonnegative envelope look like
a many-peak optimization problem.  The first reduction eliminates
later negative lobes.  Comparing derivative magnitudes on the
remaining lobe yields a unique active contact.  The level curves
and the curvature of their envelope are then consequences of
implicit differentiation; the Gaussian regime follows by perturbing
that same contact, rather than expanding at an arbitrarily chosen
angle.  All constants entering the statements are defined by the
contact equations, equality cases or Taylor coefficients; the
angles used to localize the proofs are only technical bounds.

\section{Reduction to a unique contact}\label{sec:geometry}
The angle $s=q\theta$ separates the oscillation from its envelope.
Before differentiating, we must show that later oscillations cannot
produce a larger absolute difference.  This uses only monotonicity of
the envelope, not a calculation of stationary points.

\begin{lemma}[First-negative-lobe reduction]\label{lem:reduction}
For every $p>0$ and $q>2$,
\begin{equation}\label{eq:red}
 \CC(p,q)=\max_{\pi/2\le s\le\pi}H_{p,q}(s)>1.
\end{equation}
\end{lemma}
\begin{proof}
The choice $\theta=\pi/q<\pi/2$ gives the positive gap
$1+\cos^p(\pi/q)>1$. When $\cos(q\theta)\ge0$, the absolute
oscillation gap between two numbers in $[0,1]$ is at most one.
When $\cos(q\theta)<0$, the absolute gap is
$\cos^p\theta-\cos(q\theta)$. A later negative cosine half-wave
may be translated back by an integer multiple of $2\pi$ to the
first negative half-wave, preserving the cosine and decreasing
$\theta$; since $\cos^p\theta$ is decreasing, this cannot
reduce the gap. On $\pi\le s\le3\pi/2$, whenever $s/q\le\pi/2$,
\[
 \frac{\dd}{\dd s}H_{p,q}(s)
 =-\frac pq\sin(s/q)\cos^{p-1}(s/q)+\sin s<0.
\]
Consequently the first half-wave maximizer lies in
$[\pi/2,\pi]$. If the original domain ends before $3\pi/2$,
the same derivative argument applies to its truncated part.
\end{proof}

The next step has a form independent of the Chebyshev envelope.
If $b$ is positive and decreasing, put
\[
 R_b(s)=\frac{-b'(s)}{\sin s},\qquad
 (b(s)-\cos s)'=\sin s\,[1-R_b(s)].
\]
Thus a maximum is a \emph{contact of derivative magnitudes},
$R_b=1$.  A simple monotonicity test prevents repeated contacts.

\begin{lemma}[One-crossing principle]\label{lem:crossing}
Let $b$ be positive and $C^2$ on $[\pi/2,\pi]$, with $b'<0$,
and put $R_b=-b'/\sin s$ on $[\pi/2,\pi)$.  Assume
$R_b(\pi/2)<1$ and $R_b(s)\to+\infty$ as $s\uparrow\pi$.
Suppose there is a positive function $a(s)$ and a strictly increasing
continuous function $k(s)$ such that
\[
   (\log R_b)'(s)=a(s)k(s),
\]
where $k$ is positive for all $s$ sufficiently close to $\pi$.
Then $b(s)-\cos s$ has a unique maximizer $s_b\in(\pi/2,\pi)$;
it is nondegenerate and the profile increases before and decreases
after $s_b$.
\end{lemma}
\begin{proof}
The derivative of $\log R_b$ is either positive throughout or
changes sign exactly once, from negative to positive.
Consequently $R_b$ is increasing, or first decreasing and then
increasing.  As it starts below $1$ and diverges at the right end,
it crosses $1$ exactly once, on the strictly increasing branch.
The derivative identity above gives the claimed increase and decrease.
At the crossing,
$ (b-\cos)''(s_b)=-\sin(s_b)R_b'(s_b)<0$.
\end{proof}

For the Chebyshev envelope, the relevant $k$ will be the difference
between a geometric quantity $h_q(s)$ and the exponent $p$.
Its monotonicity is the mathematical content of the uniqueness
proof; the one-crossing lemma then handles the optimizer without
further case distinctions.

\begin{theorem}[Unique nondegenerate optimizer]\label{thm:unique}
For all $p>0,q>2$ the function $H_{p,q}$ has precisely one
maximum $s_{p,q}\in(\pi/2,\pi)$, characterized by
\begin{equation}\label{eq:station}
 \sin s_{p,q}=\frac pq\sin(s_{p,q}/q)
                         \cos^{p-1}(s_{p,q}/q).
\end{equation}
The profile strictly increases before $s_{p,q}$ and strictly
decreases afterwards; $H''_{p,q}(s_{p,q})<0$. Moreover
$s_{p,q}$ and $\CC(p,q)$ are real-analytic functions of $(p,q)$
in $(0,\infty)\times(2,\infty)$.
\end{theorem}
\begin{proof}
For $s\in[\pi/2,\pi)$ set $t=s/q$ and
\[
 R(s)=\frac pq\frac{\tan t\,\cos^p t}{\sin s},\qquad
 H'_{p,q}(s)=\sin s\,[1-R(s)].
\]
Put $a=\pi/(2q)\in(0,\pi/4)$ and $L=-\log\cos a$.
The geometric restriction $a<\pi/4$ gives
$L\ge a^2/2$ and $\tan a\le\sqrt2\,a$.
Optimizing $p\exp(-pL)$ over $p>0$ uses the natural
maximum of $t\exp(-t)$ at $t=1$, and gives
\begin{equation}\label{eq:Rstart}
 R(\pi/2)=\frac pq\tan a\,\E^{-pL}
 \le\frac{\tan a}{\E qL}
 \le\frac{4\sqrt2}{\E\pi}<1.
\end{equation}
This explicit, nonsharp estimate serves only to establish the strict
initial inequality; its numerical coefficient is not an extremal
constant of the problem.
Meanwhile $R(s)\to\infty$ as $s\uparrow\pi$.
The logarithmic slope is
\begin{equation}\label{eq:logslope}
 (\log R)'(s)=\frac{\tan(s/q)}q\,[h_q(s)-p],\quad
 h_q(s)=\csc^2(s/q)-q\cot s\cot(s/q).
\end{equation}
A direct calculation gives
\begin{equation}\label{eq:W}
 h_q'(s)=\frac{\cos(s/q)}{q\sin^2s\sin^3(s/q)} W(q,s),
\end{equation}
where
\[
 W(q,s)=[q\sin(s/q)]^2
          +q\tan(s/q)\sin s\cos s-2\sin^2s.
\]
The double-angle identities give $W(2,s)=0$. For fixed
$\pi/2\le s<\pi$ and $q\ge2$ we have
\[
 \partial_q[q\sin(s/q)]
 =\sin t-t\cos t>0,\qquad
 \partial_q[q\tan(s/q)]
 =\frac{\sin t\cos t-t}{\cos^2t}<0.
\]
Since $\sin s\cos s\le0$, both variable terms in $W$
are nondecreasing with $q$, and the first strictly increases.
Thus $W(q,s)>0$ for $q>2$, hence $h_q'(s)>0$.
Since $h_q$ is strictly increasing, and $h_q(s)\to+\infty$
as $s\uparrow\pi$, the representation~\eqref{eq:logslope}
meets the one-crossing hypothesis of Lemma~\ref{lem:crossing}.
Together with~\eqref{eq:Rstart}, this gives the unique
nondegenerate optimizer and the stationary equation
\eqref{eq:station}.  The analytic implicit-function theorem applies
to that simple root.  Uniqueness makes its local analytic branches
agree throughout the connected parameter domain.
\end{proof}

The negative half-wave already yields the norm, but the preceding
positive half-wave may contain an additional stationary point.  Rather
than analyzing that point separately, we extend the same logarithmic
slope comparison to the entire first wave.  This will also explain the
integer-ladder threshold $d=m^2$.

\begin{lemma}[Monotonicity on the entire first wave]\label{lem:R142-allwave}
For every real $q>2$ the function
\[
 h_q(s)=\csc^2(s/q)-q\cot s\cot(s/q)
\]
is strictly increasing on $(0,\pi)$, with
$h_q(0+)=(q^2+2)/3$ and $h_q(\pi-)=+\infty$.
Consequently $H'_{p,q}$ has exactly one zero in $(0,\pi)$
when $0<p\le q^2$, and exactly two when $p>q^2$.
The second case has a simple strict local minimum in
$(0,\pi/2)$ followed by the unique global maximum in
$(\pi/2,\pi)$; the former case has only the latter maximum.
The threshold $q=2$ for monotonicity is sharp: for
$1<q<2$ the derivative $h_q'$ is negative for all sufficiently small $s>0$.
\end{lemma}
\begin{proof}
Formula~\eqref{eq:W} reduces the sign of $h'_q$ to that of
\[
 W(q,s)=q^2\sin^2t+q\tan t\sin s\cos s-2\sin^2s,
 \qquad t=s/q.
\]
For $\pi/2\le s<\pi$, positivity is proved in
Theorem~\ref{thm:unique}.  For $0<s<\pi/2$ set
$A(t)=\sin t-t\cos t$ and $B(t)=t-\sin t\cos t$.
Then $A,B>0$ and $(2A-B)'=2\sin t\,(t-\sin t)>0$,
so $2A>B$.  Direct differentiation at fixed $s$ gives
\[
 \partial_qW=2q\sin t\,A(t)
 -\frac{\sin s\cos s}{\cos^2t}\,B(t).
\]
The function $\omega(y)=\sin(2y)/(2y)$ decreases strictly
on $(0,\pi/2)$.  Since $q\ge2$ implies $s\ge2t$,
\[
 \omega(s)\le\omega(2t)=\omega(t)\cos(2t)<\omega(t)\cos t,
\]
and hence $\sin s\cos s<q\sin t\cos^2t$.  Therefore
\[
 \cos^2t\,\partial_qW
 >q\sin t\cos^2t\,[2A(t)-B(t)]>0.
\]
The identity $W(2,s)=0$ now implies $W(q,s)>0$
for $q>2$, throughout $0<s<\pi/2$.  Taylor expansion
gives $h_q(0+)=(q^2+2)/3$ and
\[
 W(q,s)=\frac{2}{45}(1-q^{-2})(1-4q^{-2})s^6
                 +O_q(s^8).
\]
For $1<q<2$ this coefficient is negative, proving the
last assertion.

For the stationary count, use
$H'_{p,q}=\sin s(1-R_{p,q})$ and
$(\log R_{p,q})'=(\tan(s/q)/q)(h_q-p)$.
The ratio $R_{p,q}$ is thus increasing or decreases once
and then increases.  It starts at $R_{p,q}(0+)=p/q^2$,
while $R_{p,q}(\pi/2)<1$ by~\eqref{eq:Rstart} and
$R_{p,q}(\pi-)=+\infty$.  If $p\le q^2$ the
single-minimum property forces $R<1$ on $(0,\pi/2]$;
at $p=q^2$ the strict initial descent follows from
$h_q(0+)<q^2$.  If $p>q^2$, the ratio first crosses
one downward in $(0,\pi/2)$ and then upward in
$(\pi/2,\pi)$.  No crossing occurs at the turning point of $R_{p,q}$,
because $\min R_{p,q}\le R_{p,q}(\pi/2)<1$; hence every crossing is simple,
and its sign determines the claimed type of stationary point.
\end{proof}

\begin{corollary}[Envelope derivatives and stability]\label{cor:derivative}
Writing $s=s_{p,q}$ and $E=\cos^p(s/q)$, one has
\[
 \partial_p\CC=E\log\cos(s/q)<0,\qquad
 \partial_q\CC=\frac{ps}{q^2}E\tan(s/q)>0.
\]
On every compact $K\Subset(0,\infty)\times(2,\infty)$ there
is $c_K>0$ such that
\[
 \CC(p,q)-H_{p,q}(s)\ge c_K(s-s_{p,q})^2
 \quad ((p,q)\in K,\ \pi/2\le s\le\pi).
\]
For integers $d\ge m\ge3$, $d\equiv m\pmod2$,
\[
 \Argmax_{x\in[-1,1]}|T_m(x)-x^d|
 =\{-\cos(s_{d,m}/m),\,\cos(s_{d,m}/m)\}.
\]
\end{corollary}
\begin{proof}
The envelope identities follow by differentiating
$H_{p,q}(s_{p,q})$ and using $H'_s(s_{p,q})=0$.
For stability the ratio of the gap to $(s-s_{p,q})^2$ extends
continuously across $s=s_{p,q}$ with value
$-H''_{p,q}(s_{p,q})/2>0$; its infimum on the resulting
compact set is positive. The last conclusion follows from the
Chebyshev identity, parity, and uniqueness on the positive
$x$-half-line.
\end{proof}

\section{Level geometry: phase and inverse contacts}\label{sec:phase}
At the threshold $\CC=1$, positivity of the envelope forces the
relevant signed difference to satisfy
$\cos^p\theta-\cos(q\theta)=1$.
For $q\le2$, the cosine is decreasing in its argument on the
available interval.  Therefore the equality is equivalent to
$ q\theta=N_p(\theta)$, where $N_p$ is defined below.
The critical $q$ is the slope of the \emph{first ray from the origin}
that touches the graph $\theta\mapsto N_p(\theta)$.
This derives the variational formula instead of merely introducing it.

For $0<\theta<\pi/2$ put
\begin{equation}\label{eq:NQ}
 N_p(\theta)=\arccos(\cos^p\theta-1),\quad
 Q_p(\theta)=\frac{N_p(\theta)}\theta,\quad
 q_c(p)=\min_{0<\theta\le\pi/2}Q_p(\theta),
\end{equation}
where $Q_p(\pi/2)=2$ by continuity.
\begin{theorem}[Global threshold and its geometry]\label{thm:phase}
For $0<p<2$, the minimum in~\eqref{eq:NQ} occurs at a
unique point $\theta_p\in(0,\pi/2)$ and
\[
 1<q_c(p)<2.
\]
For $p\ge2$, $q_c(p)=2$ and its only minimizer is
$\theta=\pi/2$. In the full parameter quadrant $p,q>0$,
\begin{equation}\label{eq:threshold}
 \CC(p,q)\begin{cases}<1,&q<q_c(p),\\
                          =1,&q=q_c(p),\\
                          >1,&q>q_c(p).
           \end{cases}
\end{equation}
For $0<p<2$, the functions $\theta_p$ and $q_c(p)$ are
real-analytic, $q_c'(p)>0$, $q_c''(p)<0$, and
\begin{equation}\label{eq:chord}
 1+\frac p2<q_c(p)<2.
\end{equation}
For $0<p<2$, at $q=q_c(p)$ the positive-defect maximum is an isolated
nondegenerate interior contact and the crossing is transverse
(for $p\ge2$ the contact is the endpoint $\theta=\pi/2$; see
Proposition~\ref{prop:q2}):
\begin{equation}\label{eq:crossing}
 \CC(p,q)=1+\theta_p\sin(q_c(p)\theta_p)
                 (q-q_c(p))+O_p((q-q_c(p))^2).
\end{equation}
\end{theorem}
\begin{proof}
Differentiation shows
\begin{equation}\label{eq:Nprime}
 N_p'(\theta)=\frac{p\sin\theta\cos^{p/2-1}\theta}
                      {\sqrt{2-\cos^p\theta}},\qquad
 \frac{N_p''}{N_p'}
 =\tan\theta\left(\frac1{\sin^2\theta}
                  -\frac p{2-\cos^p\theta}\right).
\end{equation}
For $0<p<2$, write $r=p/2\in(0,1)$ and $x=\cos^2\theta$.
Concavity of $x^r$ implies
$\cos^p\theta+p\sin^2\theta<2$, hence $N_p''>0$.
The quantity $J_p=\theta N_p'-N_p$ measures whether the tangent
at $\theta$ passes above or below the origin.  Its derivative is
$\theta N_p''$, so convexity makes its zero unique.

Consequently $J_p(\theta)=\theta N_p'(\theta)-N_p(\theta)$
has $J_p'(\theta)=\theta N_p''(\theta)>0$.
It tends to $-\pi/2$ at the left endpoint, and to $+\infty$
at the right endpoint (the exponent $p/2-1$ is negative).
Thus $J_p$ has exactly one zero $\theta_p$; since
$Q_p'=J_p/\theta^2$, this is the sole minimizer.
With $z=\pi/2-\theta\downarrow0$ one has
$N_p(\theta)=\pi-\sqrt2z^{p/2}+o(z^{p/2})<2\theta$
near the right endpoint; hence $q_c(p)<2$.
Also $N_p(\theta)>\pi/2$, giving $q_c(p)>1$.

For $p\ge2$ the inequality
$\cos^p\theta-1\le\cos(2\theta)$ is strict for
$0<\theta<\pi/2$, so $N_p(\theta)>2\theta$ there.
Hence the endpoint is the sole minimizer and $q_c=2$.

For $q\le1$ both amplitudes lie in $[0,1]$ and the
difference is strictly smaller than one. For $1<q\le2$
the negative signed difference cannot reach $-1$, whereas
$\cos^p\theta-\cos(q\theta)>1$ is equivalent to
$q\theta>N_p(\theta)$, because cosine is strictly
decreasing on $[0,\pi]$. Equality is possible exactly
at the minimizing contact. For $q>2$, Lemma~\ref{lem:reduction}
gives $\CC>1$. This establishes~\eqref{eq:threshold}.

The derivative $J'_p(\theta_p)>0$ yields analytic dependence
by the implicit-function theorem. Set $L=-\log\cos\theta>0$.
A direct calculation gives
\[
 \partial_pN_p=\frac{L}{\sqrt{2\E^{pL}-1}}>0,\quad
 \partial_{pp}N_p=-\frac{L^2\E^{pL}}{(2\E^{pL}-1)^{3/2}}<0,
\]
Thus the envelope formula gives
\[
 q_c'(p)=\frac{L_p}{\theta_p\sqrt{2\E^{pL_p}-1}}>0,
 \quad L_p=-\log\cos\theta_p,
\]
and
\[
 q_c''=Q_{pp}-\frac{Q_{p\theta}^2}{Q_{\theta\theta}}<0,
 \qquad Q_{\theta\theta}(p,\theta_p)
                    =N_p''(\theta_p)/\theta_p>0.
\]
The one-sided limits $q_c(0+)=1$ and $q_c(2-)=2$,
proved in Theorem~\ref{thm:phaseasym}, imply the strict
chord inequality~\eqref{eq:chord}.

To prove transversality, use
$G(\theta,q)=\cos N_p(\theta)-\cos(q\theta)$.
At $(\theta_p,q_c)$ one has $N_p=q_c\theta_p$
and $N_p'=q_c$, whence
\[
 G=G_\theta=0,\quad
 G_{\theta\theta}=-\sin N_p(\theta_p)N_p''(\theta_p)<0,\quad
 G_q=\theta_p\sin(q_c\theta_p)>0.
\]
The strict gap elsewhere and analytic stability of this
nondegenerate optimizer give~\eqref{eq:crossing}.
\end{proof}

Two different endpoint mechanisms shape $q_c$.  Near $p=0$, the
contact angle approaches $\pi/2$ on a linear scale and a logarithm
appears because the small exponent acts on $\log\cos\theta$.
Near $p=2$, the same contact becomes exponentially close to the
endpoint: equality between $z^{p/2}$ and $z$ forces a scale
$\exp[-\mathrm{const}/(2-p)]$.  The next theorem makes both
balances precise.

\begin{theorem}[Endpoint geometry of the threshold]\label{thm:phaseasym}
As $p\downarrow0$,
\begin{equation}\label{eq:smallp}
 q_c(p)=1+\frac{2p}\pi\left(\log\frac1p+1\right)+o(p),
 \qquad \frac\pi2-\theta_p\sim p.
\end{equation}
As $p\uparrow2$, writing $\delta=2-p$ and
$z_p=\pi/2-\theta_p$,
\begin{equation}\label{eq:p2}
 z_p\sim \left(\frac{p}{2\sqrt2}\right)^{\!2/(2-p)},\qquad
 2-q_c(p)\sim \frac4\pi\frac{2-p}{p}\,z_p
 \sim \frac{2(2-p)}{\E\pi}\,2^{-1/(2-p)}.
\end{equation}
\end{theorem}
\begin{proof}
Write $z=\pi/2-\theta$ and $r=p/2$.
The optimizer condition $N_p'(\theta_p)=q_c$ is
\begin{equation}\label{eq:endstation}
 q_c(p)=\frac{p\cos z_p\,(\sin z_p)^{r-1}}
                      {\sqrt{2-(\sin z_p)^{2r}}}.
\end{equation}
When $p\downarrow0$, evaluating $Q_p$ at
$\theta=\pi/2-p$ gives $\limsup q_c\le1$, while
$q_c>1$; thus $q_c\to1$. Uniform convergence of $Q_p$
on compact interior $\theta$-intervals then forces
$z_p\to0$. Equation~\eqref{eq:endstation} yields
$z_p^{1-r}\asymp p$, hence
$\log z_p=\log p+O(1)$ divided by $1-r$,
and in particular $r\log z_p\to0$.
The denominator tends to one, so $z_p/p\to1$.
Since $\cos^p\theta_p=(\sin z_p)^p$
$=1+p\log p+o(p)$, expansion of $\arccos$ at zero gives
$N_p(\theta_p)=\pi/2+p\log(1/p)+o(p)$.
Dividing by $\theta_p=\pi/2-p+o(p)$ gives~\eqref{eq:smallp}.

When $p\uparrow2$, compactness, the strict endpoint
minimizer at $p=2$, and continuity show $z_p\to0$
and $q_c\to2$. With $r=1-\delta/2$, the stationarity
equation becomes
\[
 2=\sqrt2\,r z_p^{-(1-r)}
       [1+O(z_p^{r})+O(z_p^2)+O(2-q_c)].
\]
This first implies that $z_p$ is exponentially small
in $1/(1-r)$. Furthermore, the exact expression
$2-q_c=(2/\theta_p)[\arcsin((\sin z_p)^r/\sqrt2)-z_p]$
implies $2-q_c=O(z_p^r+z_p)$, so the error in the
bracket is exponentially small and remains $o(1)$
after division by $1-r$;
logarithmic inversion therefore yields the first
asymptotic in~\eqref{eq:p2}. From the exact identity
\[
 2-q_c(p)=\frac{2}{\pi/2-z_p}
 \left[\arcsin\left(\frac{(\sin z_p)^r}{\sqrt2}\right)-z_p\right]
\]
and~\eqref{eq:endstation},
$\arcsin((\sin z_p)^r/\sqrt2)=z_p/r+o((1-r)z_p)$.
Therefore
$2-q_c\sim(4/\pi)(1-r)z_p/r$
$=(4/\pi)(2-p)z_p/p$. Finally
$(p/(2\sqrt2))^{2/(2-p)}\sim\E^{-1}2^{-1/(2-p)}$.
\end{proof}

\subsection{The exceptional line \texorpdfstring{$q=2$}{q=2}}\label{sec:q2}
Why does $q=2$ deserve a separate analysis?  It is exactly where the
first negative cosine half-wave touches the endpoint
$\theta=\pi/2$.  The competition near this endpoint is between
$\cos^p\theta$ and the quadratic vanishing of $1+\cos(2\theta)$.
The exponent $p=2$ is therefore determined by an equality of
vanishing orders, not by a fitted numerical threshold.

\begin{proposition}[Exact values and one-sided regularity]\label{prop:q2}
For $p>0$,
\begin{equation}\label{eq:q2value}
 \CC(p,2)=\begin{cases}
 1+(1-p/2)(p/4)^{p/(2-p)},&0<p<2,\\
 1,&p\ge2.
 \end{cases}
\end{equation}
For fixed $0<p<2$, $q\mapsto\CC(p,q)$ is real-analytic
in a neighborhood of $q=2$. For fixed $p\ge2$, it is $C^1$
but not $C^2$ at $q=2$, with
\begin{align}
 \CC(p,2-h)&=\cos(\pi h/2) &&(h>0\ \text{small}),\label{eq:q2left}\\
 \CC(2,2+\eta)-1&\sim\frac{\pi^2\eta^2}{8},\label{eq:q2right2}\\
 \CC(p,2+\eta)-1&\sim(\pi\eta/4)^p&&(p>2).\label{eq:q2rightp}
\end{align}
\end{proposition}
\begin{proof}
Put $x=\cos^2\theta$. For $q=2$ the signed
oscillation gap is $f(x)=1+x^{p/2}-2x$.  For $0<p<2$ it is concave
with $f(0)=1$ and $f(1)=0$, hence $f\ge0$; for $p\ge2$ one has
$-1<f(x)<1$ for $0<x\le1$, so $|f|$ attains the value $1$ only at
$x=0$.  Its maximizing
value for $0<p<2$ comes from
$x=(p/4)^{2/(2-p)}$, and its maximum is strict and
nondegenerate. It persists analytically for nearby $q$.
For $p\ge2$ the unique maximum at $q=2$ is
$\theta=\pi/2$. For $q=2-h$, the same endpoint remains
optimal when $h>0$ is sufficiently small: in terms of
$z=\pi/2-\theta$ the local signed defect is
\[
 \sin^p z+\cos\left(\frac{\pi h}{2}+(2-h)z\right),
\]
whose $z$-derivative is strictly negative near $z=0$,
uniformly for small $h\ge0$ and fixed $p\ge2$.
Away from the endpoint the maximum at $h=0$ has a
strict value gap. This proves~\eqref{eq:q2left}.
For $q=2+\eta$, write $s_{p,q}=\pi-\Delta$, and
\[
 z=\frac{\pi\eta/2+\Delta}{2+\eta}.
\]
The stationarity equation becomes
$\sin\Delta=\frac p{2+\eta}\cos z\sin^{p-1}z$,
while the excess satisfies exactly
\begin{equation}\label{eq:edgeexact}
 \CC(p,2+\eta)-1=\sin^p z-2\sin^2(\Delta/2).
\end{equation}
If $p>2$, $\Delta\sim(p/2)(\pi\eta/4)^{p-1}$ and
$z\sim\pi\eta/4$; if $p=2$, then
$\Delta\sim\pi\eta/2$, $z\sim\pi\eta/2$.
Substituting in~\eqref{eq:edgeexact} gives the two
right-hand asymptotics. Their quadratic coefficients
are incompatible with the left-hand coefficient
$-\pi^2/8$, proving failure of $C^2$ regularity.
\end{proof}

\subsection{All-level contacts and induced curvature}\label{sec:alllevels}
The phase curve in Section~\ref{sec:phase} describes the particular
height $\CC=1$.  The unique optimizer also lets us invert \emph{every}
height between one and two.  This is useful because a contact equation
is simpler than a new search over all oscillations: it exposes the
frequency or exponent needed to reach a prescribed deviation.

Fix $q>2$ and $1<c<2$, and put $s_c=\arccos(1-c)\in(\pi/2,\pi)$.
The amplitude equation at level $c$ is
$\cos^p(s/q)=c+\cos s$.  On $s\in[s_c,\pi]$ both
sides belong to $(0,1]$, and taking logarithms gives an exact
\emph{exponent budget}.
\begin{theorem}[All-level exponent contact]\label{thm:alllevel-p}
For $q>2$ and $1<c<2$ define
\begin{equation}\label{eq:inverse-p}
 \mathcal P_q(c)=\max_{s_c\le s\le\pi}
  \frac{\log(c+\cos s)}{\log\cos(s/q)}.
\end{equation}
This is finite, positive, and attained at a unique interior angle.
For all $p>0$,
\[
 \CC(p,q)\begin{cases}>c,&p<\mathcal P_q(c),\\
                       =c,&p=\mathcal P_q(c),\\
                       <c,&p>\mathcal P_q(c).
        \end{cases}
\]
The map $c\mapsto\mathcal P_q(c)$ is a real-analytic, strictly
decreasing bijection from $(1,2)$ onto $(0,\infty)$, with
\begin{equation}\label{eq:inverse-p-deriv}
 \frac{\dd}{\dd c}\mathcal P_q(c)
 =\frac{1}{(c+\cos s_c^*)\log\cos(s_c^*/q)}<0,
\end{equation}
where $s_c^*$ is the unique maximizing angle in~\eqref{eq:inverse-p}.
\end{theorem}
\begin{proof}
For $s<s_c$ one has $c+\cos s>1$, whereas
$\cos^p(s/q)\le1$, so the signed defect is strictly less than $c$.
For $s\in[s_c,\pi]$ set $L(s)=\log\cos(s/q)<0$ and
$r(s)=c+\cos s\in(0,1]$.  Then
\[
 \cos^p(s/q)-\cos s\ge c
 \quad\Longleftrightarrow\quad
 e^{pL(s)}\ge r(s)
 \quad\Longleftrightarrow\quad
 p\le\frac{\log r(s)}{L(s)}.
\]
The ratio is continuous up to both endpoints, is zero at $s_c$,
and is strictly positive at $\pi$, so its maximum
$\mathcal P_q(c)$ is finite and positive.  If $p=\mathcal P_q(c)$,
the displayed equivalence proves that every signed defect is at
most $c$, with equality at an angle realizing the maximum ratio;
hence $\CC(p,q)=c$ by Lemma~\ref{lem:reduction}.
If $p<\mathcal P_q(c)$, the ratio inequality is strict at some
angle and the norm exceeds $c$; if $p>\mathcal P_q(c)$, the norm
is strictly smaller than $c$ by compactness.
By Theorem~\ref{thm:unique}, the contact angle at
$p=\mathcal P_q(c)$ is unique and interior.  As $c\downarrow1$ evaluation at $s=\pi$ makes the ratio diverge,
while as $c\uparrow2$ its admissible interval shrinks to $\pi$
and the ratio tends uniformly to zero.  The maximizing angle $s^*$ of
the ratio $\rho$ is nondegenerate: with $P=\mathcal P_q(c)$ and
$\varphi=P\,L-\log r\le0$ one has $\rho-P=\varphi/|L|$ and
$\varphi''(s^*)=H_{P,q}''(s^*)/r(s^*)<0$, hence $\rho''(s^*)<0$.
Analyticity and the
derivative formula follow from the analytic implicit-function theorem
(or differentiating~\eqref{eq:inverse-p} at the unique maximizing angle).
\end{proof}

A dual formula inverts the frequency.  Unlike the initial
one-peak theorem, the frequency contact has a useful global form:
it covers levels reached on either side of $q=2$.  Its proof must
retain the full domain rather than extrapolate the $q>2$ theorem.
\begin{theorem}[Global superunit frequency foliation]\label{thm:alllevel-q}
For every $p>0$ and every $1<c<2$, set
\[
 \theta_{\max}=\arccos((c-1)^{1/p}),\qquad
 N_{p,c}(\theta)=\arccos(\cos^p\theta-c),
 \quad 0<\theta\le\theta_{\max}.
\]
The frequency contact
\begin{equation}\label{eq:inverse-q}
 \Lambda_p(c)=\min_{0<\theta\le\theta_{\max}}
                   \frac{N_{p,c}(\theta)}{\theta}
\end{equation}
has a unique interior minimizing angle $\theta_c$, and
\begin{equation}\label{eq:alllevel-q-signs}
 \CC(p,q)\begin{cases}<c,&q<\Lambda_p(c),\\
                       =c,&q=\Lambda_p(c),\\
                       >c,&q>\Lambda_p(c).
        \end{cases}
\end{equation}
The map $(p,c)\mapsto\Lambda_p(c)$ is real-analytic on
$(0,\infty)\times(1,2)$, strictly increasing in each variable,
and the angle $\theta_c$ is the unique nondegenerate optimizer
at $q=\Lambda_p(c)$.  Writing $s=q\theta_c\in(\pi/2,\pi)$,
the contact equations and sensitivities are
\begin{align}
 \cos^p\theta_c-\cos s&=c,\qquad
 p\sin\theta_c\cos^{p-1}\theta_c=q\sin s,
 \label{eq:alllevel-station}\\
 \partial_c\Lambda_p(c)&=\frac1{\theta_c\sin s}>0,\qquad
 \partial_p\Lambda_p(c)
 =-\frac{\cos^p\theta_c\log\cos\theta_c}
                {\theta_c\sin s}>0.
 \label{eq:alllevel-sensitivity}
\end{align}
Furthermore,
\[
 \lim_{c\downarrow1}\Lambda_p(c)=q_c(p),\qquad
 \lim_{c\uparrow2}\Lambda_p(c)=+\infty.
\]
For $p\ge2$ every such level is reached at $q>2$; for
$0<p<2$ the lower levels are reached already with $q<2$.
\end{theorem}
\begin{proof}
The numerator in~\eqref{eq:inverse-q} tends to
$\arccos(1-c)>0$ as $\theta\downarrow0$, so the quotient
diverges there and its minimum is attained.  Write
$\lambda=\Lambda_p(c)$ and take a minimizing angle $\theta_c$.
The equality $\lambda\theta_c=N_{p,c}(\theta_c)$ gives a
signed gap equal to $c$.

For $q\le2$ the angle $q\theta$ belongs to $[0,\pi]$, where
cosine is decreasing.  For $q>2$, the translation argument of Lemma~\ref{lem:reduction}
replaces every angle with defect at least $c>1$ by one with
$q\theta\in[\pi/2,\pi]$ and no smaller defect.
In either case a signed defect at least $c$ requires
an admissible $\theta$ with $\cos^p\theta\ge c-1$ and
$q\theta\ge N_{p,c}(\theta)$, hence $q\ge\lambda$.
Equality at $q=\lambda$ is attained by construction, and a
strictly larger defect there would imply $q>\lambda$.
Therefore $\CC(p,q)<c$ if $q<\lambda$ and
$\CC(p,\lambda)=c$.
For $q>\lambda$ with $q\le2$, evaluate the defect at
$\theta_c$: then $q\theta_c<\pi$ and it is strictly greater
than $c$.  For $q>\max\{2,\lambda\}$, use the strict
$q$-monotonicity from Corollary~\ref{cor:derivative},
together with the preceding result at $q=\lambda$ or $q=2$;
when $\lambda<2$, evaluation at $\theta_c$ gives
$\CC(p,2)>c$.
This proves~\eqref{eq:alllevel-q-signs}.

We next prove uniqueness when $\lambda\le2$.  Necessarily
$p<2$, since Proposition~\ref{prop:q2} gives
$\CC(p,2)=1$ for $p\ge2$.
For $0<p\le2$ the curve $N_{p,c}$ is strictly convex.
To see this, write $E=\cos^p\theta$, $v=c-E\in(0,1)$,
$u=\tan\theta$, $A=1-(p-1)u^2$.  Differentiation gives
\begin{equation}\label{eq:alllevel-convex}
 N_{p,c}''(\theta)=\frac{pE}{(1-v^2)^{3/2}}
 \left[A(1-v^2)+pEu^2v\right]>0.
\end{equation}
If $A\ge0$, positivity is immediate.  If $A<0$,
the bracket is strictly increasing in $v\ge0$.
At $v_0=1-E$ its value is
\[
 \frac{E}{\cos^2\theta}
 \bigl(2-E-p\sin^2\theta\bigr)>0
 \qquad(0<p\le2),
\]
where the last inequality follows from the concavity inequality
$\cos^p\theta\le1-(p/2)\sin^2\theta$.
Since $v>v_0$,~\eqref{eq:alllevel-convex} follows.
For the quotient $N_{p,c}(\theta)/\theta$, the derivative
has the sign of $J=\theta N_{p,c}'-N_{p,c}$, and
$J'=\theta N_{p,c}''>0$.  Moreover $J\to-\arccos(1-c)$
at the left endpoint and $J\to+\infty$ at the right endpoint.
Thus the minimizing angle is unique and interior, with
$N_{p,c}''(\theta_c)>0$.  At contact,
$G_{\theta\theta}=-\sin s\,N_{p,c}''(\theta_c)<0$
for $G(\theta)=\cos^p\theta-\cos(q\theta)$.
When $\lambda>2$, uniqueness and nondegeneracy instead follow
directly from Theorem~\ref{thm:unique}; the minimizing angle
cannot be an endpoint because the corresponding value is
attained at the unique interior maximizing angle.

The analytic implicit-function theorem applies in both sectors:
for the contact system $F_1=\cos^p\theta-\cos(q\theta)-c$,
$F_2=\partial_\theta F_1$ the Jacobian with respect to $(\theta,q)$
equals $-\theta\sin s\,G_{\theta\theta}\ne0$,
and at the $q=2$ crossing with $p<2$ the same interior,
nondegenerate contact persists.  Envelope differentiation of
$N_{p,c}(\theta_c)/\theta_c$ gives
$\partial_c\Lambda=1/(\theta_c\sin s)$ and
$\partial_p\Lambda=-E\log\cos\theta_c/(\theta_c\sin s)$.
At the critical point, $N_{p,c}'=N_{p,c}/\theta_c=q$,
which is equivalent to the second contact equation.
Finally $N_{p,c}>N_{p,1}$ and the admissible interval expands
as $c\downarrow1$, giving $\Lambda_p(c)\downarrow q_c(p)$;
for $p\ge2$ the endpoint can be approximated by
$\theta_{\max}\uparrow\pi/2$.  As $c\uparrow2$,
$\theta_{\max}\downarrow0$ and
$\Lambda_p(c)\ge\pi/(2\theta_{\max})\to\infty$.
\end{proof}

\begin{proposition}[Exponent inversion below frequency two]\label{prop:R13-lowq-inverse}
For $1<q\le2$ and
$1<c<c_{\max}(q)=1-\cos(q\pi/2)$, put
$s_0=\arccos(1-c)$ and
\[
 \mathcal P_q(c)=\max_{s_0\le s\le q\pi/2}
 \frac{\log(c+\cos s)}{\log\cos(s/q)},
\]
interpreting the quotient at the right endpoint as zero.  The
maximizer is unique and interior, and
\[
 \CC(p,q)\begin{cases}>c,&p<\mathcal P_q(c),\\
 =c,&p=\mathcal P_q(c),\\
 <c,&p>\mathcal P_q(c).
 \end{cases}
\]
For $q\le1$ the superunit regime is empty, and for $1<q<2$
no $c\ge c_{\max}(q)$ is attained at any positive $p$.
The exponent and frequency inverses agree on their common
attainable domain: $p=\mathcal P_q(c)$ if and only if
$q=\Lambda_p(c)$.
\end{proposition}
\begin{proof}
On $1<q\le2$ the entire cosine phase $q\theta$ lies in
$[0,\pi]$, where cosine decreases.  A signed gap above one
requires $s=q\theta\ge s_0$ and $c+\cos s\in(0,1)$.
Taking logarithms in $\cos^p(s/q)\ge c+\cos s$
reverses the inequality, as the denominator is negative,
and yields precisely $p\le\mathcal P_q(c)$.  The ratio
vanishes at both endpoints and is positive somewhere inside;
the right-hand limit is zero because $\log\cos(s/q)\to-\infty$.
By Theorem~\ref{thm:alllevel-q}, the superunit contact at the
threshold is unique, strictly interior and nondegenerate; hence
so is the maximizing angle of this ratio.  Strict inequalities
follow from pointwise strict monotonicity in $p$ at the
active angle and compactness.  Finally, $p\downarrow0$ gives
the maximal attainable height $1-\cos(q\pi/2)$, while
$q\le1$ never enters a negative cosine half-wave of sufficient
height.  The equivalence with $q=\Lambda_p(c)$ follows from
uniqueness of the contact and the threshold identities.
\end{proof}

Eliminating an optimizer induces an additional, positive
\emph{curvature correction}.  This elementary Schur-complement
mechanism will reappear in the second finite-$p$ Gaussian term.
\begin{theorem}[Rank-one contact curvature]\label{thm:contact-hessian}
For $p>0,q>2$, let $\theta=s_{p,q}/q$, $s=q\theta$, and write
$E=\cos^p\theta$, $L=\log\cos\theta$.  Define
\[
 K=-\bigl[pE((p-1)\tan^2\theta-1)+q^2\cos s\bigr]>0,
 \quad u_p=-E\tan\theta(1+pL),\quad
 u_q=\sin s+s\cos s.
\]
Then the exact Hessian of the value surface is
\begin{equation}\label{eq:rankone}
 \nabla^2\CC(p,q)=
 \begin{pmatrix}EL^2&0\\0&\theta^2\cos s\end{pmatrix}
 +\frac1K
 \begin{pmatrix}u_p\\u_q\end{pmatrix}
 \begin{pmatrix}u_p&u_q\end{pmatrix}.
\end{equation}
Consequently $p\mapsto\CC(p,q)$ is strictly convex for every
fixed $q>2$.  For $p\ge2$ the second frequency derivative takes both signs;
Section~\ref{sec:frequency-curvature} determines its exact number of zeros, including $0<p<2$.
\end{theorem}
\begin{proof}
Write $G(p,q,\theta)=\cos^p\theta-\cos(q\theta)$.
At the unique optimizer, $G_\theta=0$ and
$G_{\theta\theta}=-K<0$.  Differentiating this equation gives
$\theta_i=G_{\theta i}/K$ for $i=p,q$, hence the envelope identity
\[
 \CC_{ij}=G_{ij}+G_{i\theta}G_{\theta j}/K.
\]
The direct parameter Hessian is diagonal with entries $EL^2$
and $\theta^2\cos s$, and the optimizer-coupling derivatives are
$G_{p\theta}=u_p$, $G_{q\theta}=u_q$.
This proves~\eqref{eq:rankone}.  Since $E>0$ and $L\ne0$,
$\CC_{pp}\ge EL^2>0$.
For $p\ge2$, Proposition~\ref{prop:q2} gives
$\CC(p,2)=1$ and
$\lim_{q\downarrow2}(\CC(p,q)-1)/(q-2)=0$.
On $(2,\infty)$ the function is analytic and strictly increasing
by Corollary~\ref{cor:derivative}, and it remains bounded above by
$2$.  It cannot be globally concave: a concave function whose
right slope at $2$ is zero cannot be strictly increasing.
It cannot be globally convex either: a strictly increasing convex
function on $(2,\infty)$ cannot stay bounded above.
Thus $\CC_{qq}$ takes both positive and negative values, and
continuity forces a sign-changing zero in between.
\end{proof}

\section{Curvature and turning points}\label{sec:frequency-curvature}
The rank-one term in~\eqref{eq:rankone} is the price of moving the
contact when a parameter changes.  Its competition with the direct
negative cosine curvature is the correct object for the number of
frequency inflections.  It would be misleading to transfer the
\emph{diagonal} inflection theorem from~\cite{P01}: here $p$ is fixed
and only $q$ moves.

\begin{theorem}[Turning of the active angle and mixed curvature]\label{thm:R13-mixed}
For fixed $q>2$, the unique contact $s_{p,q}\in(\pi/2,\pi)$
has exactly one nondegenerate minimum as $p$ varies.  Its location
$p_*(q)$ is characterized by the natural balance
\begin{equation}\label{eq:R13-pstar}
 p_*\bigl[-\log\cos(s_{p_*,q}/q)\bigr]=1.
\end{equation}
Moreover
\[
 \CC_{pq}(p,q)\begin{cases}>0,&0<p<p_*(q),\\
 =0,&p=p_*(q),\\ <0,&p>p_*(q).
 \end{cases}
\]
As $q\to\infty$, if $s_*\in(2\pi/3,\pi)$ is the unique solution
of $s_*\sin s_*=2/e$, then
$p_*(q)=2q^2/s_*^2+O(1)$.
\end{theorem}
\begin{proof}
Write $a=s/q$, $E=\cos^p a$, $\ell=-\log\cos a$ and
$K=-G_{aa}>0$.  Differentiation of $G_a=0$ gives
\[
 s_p=\frac{qG_{ap}}K
     =-\frac{qE\tan a}K(1-p\ell).
\]
At fixed $q>2$, $a\in(\pi/(2q),\pi/q)$, so $\ell$ is
bounded above and away from zero.  Thus $p\ell$ tends to zero
and infinity at the respective endpoints $p\downarrow0$ and
$p\to\infty$.  At any crossing of $p\ell=1$ we have $s_p=0$
and $(p\ell)_p=\ell>0$.  Every crossing goes in the same
direction; there is exactly one.  Differentiating $s_p$ again
at the crossing gives
$s_{pp}=qE\tan(a)\ell/K>0$.

For its mixed derivative the rank-one formula gives
$\CC_{pq}=u_pu_q/K$, with
$u_p=-E\tan a(1-p\ell)$ and
$u_q=\sin s+s\cos s<0$.  The last inequality follows from
Lemma~\ref{lem:R13-localize} below (or the weaker localization
$s>2\pi/3$): there $\tan s>-\sqrt3>-s$, so
$u_q=\cos s\,(\tan s+s)<0$.  This proves the sign rule.
Finally stationarity combined with $p\ell=1$ reduces to
\[
 s\sin s=e^{-1}\frac{a\tan a}{\ell(a)}.
\]
Because $a\tan a/\ell(a)=2+O(a^2)$, the unique contact tends
to the root $s_*$, and $1/\ell(a)=2/a^2+O(1)$ gives the stated
asymptotic formula.  The root $s_*$ is intrinsic; no decimal
threshold is used.\end{proof}

\begin{corollary}[Next term of the turning exponent]\label{cor:R142-turnexp}
With $s_*$ from~\eqref{eq:turning} and
$u_*=\sin s_*+s_*\cos s_*<0$, as $q\to\infty$,
\[
 p_*(q)=\frac{2q^2}{s_*^2}-\frac13
           -\frac{4}{3\E s_*u_*}+O(q^{-2}).
\]
\end{corollary}
\begin{proof}
At the turning contact write $a=s/q$ and
$\ell(a)=-\log\cos a$.  The relations $p\ell(a)=1$
and~\eqref{eq:station} give the exact equation
$s\sin s=\E^{-1}a\tan a/\ell(a)$.  As $a\to0$,
\[
 \frac{a\tan a}{\ell(a)}=2+\frac{a^2}{3}+O(a^4),
 \qquad \frac1{\ell(a)}=\frac2{a^2}-\frac13+O(a^2).
\]
Since the derivative of $s\sin s$ at $s=s_*$ equals
$u_*\ne0$, one has
$s=s_*+a^2/(3\E u_*)+O(a^4)$.
Substituting $a=s/q$ into $p=1/\ell(a)$ and expanding
produces the stated constant term, with remainder $O(q^{-2})$.
\end{proof}

To count the zeros of $\CC_{qq}$ we require a little more than
uniqueness of the optimizer.  The useful fact is that every possible
zero of the curvature crosses zero in the \emph{same direction}.
It is a local argument with a global consequence.

\begin{lemma}[Location of the active contact]\label{lem:R13-localize}
If $p\ge1$ and $q>2$, the active angle satisfies
$s_{p,q}>5\pi/6$.  The same holds for $q=2$ and $1\le p<2$
on its nondegenerate interior branch.  If $0<p\le1$ and
$q>2$, the weaker bound $s_{p,q}>2\pi/3$ holds.
\end{lemma}
\begin{proof}
For $s\in[\pi/2,\pi]$ put $t=s/q$, $\ell=-\log\cos t$ and
\[
 R_{p,q}(s)=\frac pq\frac{\sin t\cos^{p-1}t}{\sin s}.
\]
Its crossing through one is the stationary condition, with
$H_s=\sin s(1-R_{p,q})$.  For $s_0=5\pi/6$ and
$t=s_0/q\le5\pi/12$ we have
$R(s_0)=2pt\sin t\exp[-(p-1)\ell]/s_0$.
If $\ell\ge1$, the factor in $p\ge1$ decreases and
$R(s_0)\le2t\sin t/s_0<1$.  If $\ell<1$, maximization in
$p\ge1$ gives
\[
 R(s_0)\le\frac2{e s_0}\frac{t\tan t}{\ell(t)}<1.
\]
Indeed $t\tan t/\ell(t)$ increases strictly on $(0,\pi/2)$:
the ratio of the derivatives of numerator and denominator equals
$1+t/(\sin t\cos t)$, which strictly increases.  As
$t<\arccos(e^{-1})<s_0/2$, we have
$(t\tan t)/\ell(t)<(s_0/2)e$.  The one-crossing lemma now
places the root to the right of $s_0$.

If $0<p\le1$ and $s\in[\pi/2,2\pi/3]$, then $t=s/q<\pi/3$.
Using $pe^{-p\ell}\le(e\ell)^{-1}$ and
$\ell\ge t^2/2$ gives
\[
 R_{p,q}(s)\le\frac2{e s\sin s}\frac{\tan t}{t}
 \le\frac{24}{e\pi^2}<1.
\]
The same one-crossing argument yields the weaker bound.
For $q=2$, $1\le p<2$ the explicit maximum of
$1+x^p-2x^2$ is unique and lies at $x=\cos a=(p/4)^{1/(2-p)}$,
which decreases in $p$; hence $\cos a\le1/4<(\sqrt6-\sqrt2)/4=\cos(5\pi/12)$
and $s=2a>5\pi/6$.  These angles are only localization tools,
not sharp constants of the theory.\end{proof}

\begin{theorem}[Complete frequency-curvature phase]\label{thm:R13-curvature}
There exists a unique exponent $p_{\rm c}\in(1,2)$, defined
exactly by
\begin{equation}\label{eq:R13-pc}
 1+k(2a)\,[1+a\cot a-(p-1)a\tan a]=0,
 \qquad \cos^{p-2}a=4/p,\quad p\in(1,2),
\end{equation}
where $k(s)=s\cos s/(\sin s+s\cos s)$ and $a\in(0,\pi/2)$.
For every $q>2$:
\begin{align*}
 0<p\le p_{\rm c}&\Longrightarrow \CC_{qq}(p,q)<0,\\
 p>p_{\rm c}&\Longrightarrow
 \begin{cases}
 \CC_{qq}(p,q)>0,&2<q<q_{\rm inf}(p),\\
 \CC_{qq}(p,q_{\rm inf}(p))=0,\\
 \CC_{qq}(p,q)<0,&q>q_{\rm inf}(p),
 \end{cases}
\end{align*}
with a unique simple zero $q_{\rm inf}(p)>2$ satisfying
$\CC_{qqq}(p,q_{\rm inf})<0$.
The inflection curve is analytic for $p>p_{\rm c}$ and tends
to $(p_{\rm c},2)$ at its lower endpoint.  The point $p_{\rm c}$
is a contact-curvature threshold, not an empirically fitted number.
\end{theorem}
\begin{proof}
Let $G(p,q,a)=\cos^pa-\cos(qa)$ and $s=qa$ in the
unique interior maximum, and write $K=-G_{aa}>0$.  Set
\[
 f_p(a)=p a\sin a\cos^{p-1}a,
 \quad u(s)=\sin s+s\cos s,\quad
 k(s)=\frac{s\cos s}{u(s)},
\]
\[
 w_p(a)=\frac{a f'_p(a)}{f_p(a)}
       =1+a\cot a-(p-1)a\tan a,
 \quad L=1+k(s)w_p(a).
\]
The stationary equation is $s\sin s=f_p(a)$.  The envelope
identities are
\begin{equation}\label{eq:R13-curvature-factor}
 a_q=\frac{u(s)}K<0,
 \quad \CC_q=a\sin s,
 \quad\boxed{\CC_{qq}=a_q\sin s\,L.}
\end{equation}
For $p\ge1$, Lemma~\ref{lem:R13-localize} places $s$ in
$(5\pi/6,\pi)$, so $u<0$ and $k>0$.  For $p\le1$ the
weaker bound also gives $u<0$, $k>0$, while
$w_p(a)=1+a\cot a+(1-p)a\tan a>0$.  Hence
$\CC_{qq}<0$ throughout $0<p\le1$.

For $p>1$, inspect any hypothetical zero $L=0$.
Put $t=-\tan s/s\in(0,1)$ and
$Q(s)=[s\sec^2s-\tan s]/s^2>0$.  The zero relation is
$w_p=-1/k=t-1$.  Eliminating $p-1$ from $w_p$ gives
\begin{equation}\label{eq:R13-wprime}
 w'_p(a)=-\frac{2-t}a-a\csc^2a
 -\frac{2+a\cot a-t}{\sin a\cos a}
 <-\frac{2-t}a.
\end{equation}
Differentiation of $s\sin s=f_p(a)$ along the stationary
contact gives, at a zero,
$s_a=-\tan s/a$.  As $k_s/k^2=-Q(s)$,
\[
 \left.\frac{1}{k}\frac{dL}{da}\right|_{L=0}
 =w'_p(a)+\frac{(-\tan s)Q(s)}a.
\]
Because $s>5\pi/6>5/2$, $|\tan s|<1$, and
$\sec^2s<2$,
\[
 t+(-\tan s)Q(s)<\frac3s+\frac1{s^2}
 <\frac{34}{25}<2.
\]
Thus $L_a<0$ in every zero, and $a_q<0$ forces
\begin{equation}\label{eq:R13-crossing}
 \boxed{L_q>0\quad\text{at every zero of }L.}
\end{equation}
All such zeros, if any, are simple and cross from negative to
positive; two cannot coexist at fixed $p$.  Moreover $L\to3>0$
as $q\to\infty$.

At $q=2$ and $0<p<2$, the exact contact is
$a(p)=\arccos[(p/4)^{1/(2-p)}]$ and
$K=4(2-p)\sin^2a>0$.  For $p=1$ we have $L>0$;
as $p\uparrow2$, $a\uparrow\pi/2$ and $L\to-\infty$.
We show that there is exactly one zero in $(1,2)$.
At every such zero $p\ell(a)>1$, since
\[
 p\ell(a)=\frac{p\log(4/p)}{2-p}>1
 \quad (1\le p<2).
\]
Implicit differentiation in $p$ on $q=2$ yields
$a_p=E\tan(a)(p\ell-1)/K>0$.  At any zero, the chain
rule together with $k_s/k^2=-Q$ gives
\[
 \frac{dL(p,2)}{dp}
 =k\left\{[w'_p(a)+2Q(2a)]a_p-a\tan a\right\}.
\]
The inequality
\[
 \frac{2-t}a-2Q(2a)
 =\frac{2}{s^2}[s(2-\sec^2s)+2\tan s]
 \ge\frac{2}{s^2}\left(\frac{2s}{3}
                    -\frac{2}{\sqrt3}\right)>0
\]
uses only $s=2a>5\pi/6$.  In combination with
\eqref{eq:R13-wprime} it implies $dL(p,2)/dp<0$ in
\emph{every} zero, so the boundary root $p_{\rm c}$ is
unique.  By~\eqref{eq:R13-crossing} the sign at the boundary
persists until the sole possible upward crossing as $q$
increases: for $p\le p_{\rm c}$ there is none, whereas
for $p_{\rm c}<p<2$ there is exactly one.  For $p\ge2$
the boundary sign $L<0$ follows from $a\to\pi/2$ as
$q\downarrow2$, so the same argument gives exactly one
root.  Differentiating~\eqref{eq:R13-curvature-factor}
at that zero yields
$\CC_{qqq}=a_q\sin s L_q<0$.
The implicit-function theorem supplies analyticity of the
inflection curve and its limiting boundary contact.
\end{proof}

\begin{remark}[Boundary and numerical orientation]
The exact formula at $q=2$, $0<p<2$, is
Proposition~\ref{prop:q2}:
\[
 \CC(p,2)=1+\left(1-\frac p2\right)
                     \left(\frac p4\right)^{p/(2-p)}.
\]
This elementary boundary identity is included for completeness
and is not claimed as a new principal result.  The value
$p_{\rm c}\approx1.3123158126$ merely locates the root of
\eqref{eq:R13-pc}; numerical precision does not enter the
proof.  The second derivative here is at fixed $p$, whereas
\cite{P01} studies $\frac{d^2}{dt^2}\CC(t,t)$.
\end{remark}

\section{Gaussian optimizer and finite-parameter crossovers}\label{sec:gaussian}
The Gaussian optimizer is controlled by the same one-crossing
principle as the finite profile.  Its turning point has an additional
interpretation: the stationarity equation and the change of direction
of the optimizer become compatible precisely when the
exponential argument equals one.  The constant $2/\E$ below is the
value of $2t\exp(-t)$ at this natural balance $t=1$.

Let
$h_\beta(s)=\exp(-s^2/(2\beta^2))-\cos s$.
\begin{theorem}[Unique Gaussian optimizer]\label{thm:gauss}
For every $\beta>0$ there is exactly one nondegenerate
maximizer $s_\beta\in(\pi/2,\pi)$ of $h_\beta$. It solves
\begin{equation}\label{eq:gaussroot}
 \sin s_\beta=\frac{s_\beta}{\beta^2}
                     \exp(-s_\beta^2/(2\beta^2)).
\end{equation}
Both $s_\beta$ and $F(\beta)$ are analytic on $(0,\infty)$,
and
$F'(\beta)=s_\beta^2\beta^{-3}\exp(-s_\beta^2/(2\beta^2))>0$.
The branch $s_\beta$ has exactly one turning point: it
strictly decreases on $(0,\beta_*)$, strictly increases on
$(\beta_*,\infty)$, and tends to $\pi$ at both ends. Here
\begin{equation}\label{eq:turning}
 s_*\sin s_*=2/\E,\quad s_*\in(\pi/2,\pi),\quad
 \beta_*=s_*/\sqrt2,\qquad
 s_\beta\ge s_*\ \text{with equality exactly at }\beta=\beta_*.
\end{equation}
\end{theorem}
\begin{proof}
With $R_\beta(s)=\frac{s}{\beta^2\sin s}
\exp(-s^2/(2\beta^2))$, one has
$h_\beta'=\sin s(1-R_\beta)$ and
\[
 (\log R_\beta)'=s\left(g(s)-\beta^{-2}\right),
 \quad g(s)=\frac{1-s\cot s}{s^2}.
\]
The numerator of $g'$ after multiplication by the positive
factor $s^3\sin^2s$ is
\[
 s^2+s\sin s\cos s-2\sin^2s
 \ge\frac{\pi s}{2}-2>0\quad(\pi/2\le s<\pi).
\]
Here $\sin s\cos s\ge\cos s\ge-(s-\pi/2)$ and
$\sin^2s\le1$. Thus $g$ increases; the logarithmic derivative of $R_\beta$
has the one-crossing form with $a(s)=s$ and
$k(s)=g(s)-\beta^{-2}$.  At $s=\pi/2$,
$R_\beta\le4/(\E\pi)<1$, while $R_\beta\to\infty$
as $s\uparrow\pi$.  Lemma~\ref{lem:crossing} gives the unique
simple crossing. Analyticity and $F'$ follow as in Theorem~\ref{thm:unique}.

Write $a=(2\beta^2)^{-1}$ and differentiate
$\sin s-2as\exp(-as^2)=0$ along the optimizer:
\[
 \frac{\dd s}{\dd a}=
 \frac{2s\exp(-as^2)(1-as^2)}{h_\beta''(s)}.
\]
Since $h_\beta''(s)<0$, the derivative changes sign
only when $as^2=1$. Together with stationarity this
is equivalent to $s\sin s=2/\E$. The function $s\sin s$ is strictly concave on
$(\pi/2,\pi)$, starts above $2/\E$ and ends at zero;
it therefore crosses that level exactly once, on its descending
branch.  Both limiting profiles, as $a\downarrow0$ and
$a\uparrow\infty$, have their unique maximum at $s=\pi$.
The optimizer must therefore turn at least once, and the unique
solution of~\eqref{eq:turning} shows that it can turn only once.
It attains its global minimum $s_*$ there.  Returning to $\beta$
proves the monotonicity and the sharp lower bound in the theorem.
\end{proof}

\begin{proposition}[Early-wave Gaussian contacts]\label{prop:R142-gausswave}
On $(0,\pi)$, the derivative $h_\beta'$ has one simple
zero when $\beta\ge1$ and two simple zeros when $0<\beta<1$.
In the latter case the earlier stationary point is a strict
local minimum.  Thus the same transition that occurs at
$p=q^2$ in Lemma~\ref{lem:R142-allwave} occurs at
$\beta=q/\sqrt p=1$ in the Gaussian scaling.
\end{proposition}
\begin{proof}
With $R_\beta(s)=s\exp[-s^2/(2\beta^2)]/
(\beta^2\sin s)$,
\[
 (\log R_\beta)'=s\,[g(s)-\beta^{-2}],
 \qquad g(s)=\frac{1-s\cot s}{s^2}.
\]
The derivative $g'(s)$ has the sign of
\[
 D(s)=s^2+s\sin s\cos s-2\sin^2s.
\]
For fixed $s\in(0,\pi)$,
$W(q,s)\nearrow D(s)>0$ as $q\to\infty$:
strict positivity and $q$-monotonicity of $W$ follow
from the proof of Lemma~\ref{lem:R142-allwave} and
Theorem~\ref{thm:unique}.  Hence $g$ increases strictly,
with $g(0+)=1/3$ and $g(\pi-)=+\infty$.
As $R_\beta(0+)=\beta^{-2}$,
$R_\beta(\pi/2)\le4/(\E\pi)<1$, and
$R_\beta(\pi-)=+\infty$, the one-minimum argument
from Lemma~\ref{lem:R142-allwave} gives the counts.
\end{proof}

\begin{theorem}[Single inflection of the Gaussian contact]\label{thm:R142-gaussinflection}
There is exactly one $\beta_{\rm inf}>0$ such that
$F''(\beta_{\rm inf})=0$, and this zero is simple.
The function $F$ is strictly convex for
$\beta<\beta_{\rm inf}$ and strictly concave for
$\beta>\beta_{\rm inf}$.  The inflection contact
$s=s_{\beta_{\rm inf}}$ is specified naturally by
\[
 s\sin s=v^2\exp(-v^2/2),\qquad
 v^2=3+\frac{\tan s}{s},\qquad
 \beta_{\rm inf}=s/v,\quad 5\pi/6<s<\pi.
\]
\end{theorem}
\begin{proof}
Write $s=s_\beta$, $v=s/\beta$,
$u(s)=\sin s+s\cos s$,
$k(s)=s\cos s/u(s)>0$ and $w(v)=2-v^2$.
The optimizer satisfies $s\sin s=v^2\exp(-v^2/2)$.
By Theorem~\ref{thm:gauss} and~\eqref{eq:gaussroot},
$F'(\beta)=s^2\beta^{-3}\E^{-v^2/2}=v\sin s$.  Implicit differentiation of
\eqref{eq:gaussroot} gives $s\,\partial_s(\sin s-s\beta^{-2}\E^{-s^2/(2\beta^2)})
=u-w\sin s=s\,h_\beta''(s)<0$ and hence
$v_\beta'=-u(s)/(\beta^2h_\beta''(s))<0$.  Moreover $s_*>5\pi/6$, because
$\tfrac{5\pi}{6}\sin\tfrac{5\pi}{6}=\tfrac{5\pi}{12}>2/\E$ and $s\sin s$
decreases on $[5\pi/6,\pi]$ (its derivative is $u<0$ there).
It follows from~\eqref{eq:turning} that
$s\ge s_*>5\pi/6$, so $u<0$, and
\[
 F''(\beta)=v_\beta'\sin s\,[1+k(s)w(v)].
\]
As a function of $v>0$, the factor $J=1+k(s(v))w(v)$
tends to $3$ at $v\downarrow0$ and to $-\infty$
at $v\to\infty$.  At any zero $J=0$,
$v^2=2+1/k>2$ and implicit differentiation gives
$s_v=-\tan s/v$.  Since
\[
 \frac{k_s}{k^2}=-Q(s),\qquad
 Q(s)=\frac{s\sec^2s-\tan s}{s^2}>0,
\]
we have at such a zero
\[
 \frac{J_v}{k}=-2v+
                    \frac{(-\tan s)Q(s)}v<0.
\]
Indeed, for $s>5\pi/6>2$, writing $t=-\tan s$
gives $0<t<1/\sqrt3$, and
$tQ=t(1+t^2)/s+t^2/s^2<3/4<2v^2$.
Thus every zero of $J$ is a strict downward crossing
as $v$ increases, so there is exactly one.  Since
$v$ decreases with $\beta$ and $v_\beta'<0$, the
claimed signs and simplicity of $F''$ follow.
The equation $J=0$ is precisely $v^2=3+\tan s/s$.

\end{proof}

\subsection{An active-jet law for the Gaussian correction}\label{sec:contactjet}
A perturbation of an entire amplitude profile seems to carry
infinitely many degrees of freedom.  Near a unique nondegenerate
contact, however, the \emph{first-order value and location} are
controlled by just two evaluations of the perturbation.  This local
fact should not be confused with an exact global quotient of all
possible profiles.

\begin{lemma}[Second-order envelope and active contact jets]
\label{lem:activejets}
Let $h\in C^4(I)$, $I=[a,b]$, have a unique interior global
maximum at $s_0$ with $h''(s_0)=-k<0$.  Suppose
\[
 h_\epsilon(s)=h(s)+\epsilon f(s)+\epsilon^2g(s)
                         +O_{C^2(I)}(\epsilon^3),
\]
where $f\in C^3(I)$ and $g\in C^2(I)$.  For sufficiently small
$\epsilon$, $h_\epsilon$ has a unique maximizer $s_\epsilon$, and
\begin{align*}
 s_\epsilon&=s_0+\epsilon\frac{f'(s_0)}k+O(\epsilon^2),\\
 \max_I h_\epsilon&=h(s_0)+\epsilon f(s_0)
 +\epsilon^2\left[g(s_0)+\frac{f'(s_0)^2}{2k}\right]
 +O(\epsilon^3).
\end{align*}
For any finite-dimensional linear space $R$ of allowed perturbations
$f$, the minimal linear carrier preserving both first-order value
and first-order optimizer shift is the quotient
\[
 R/\{f\in R:f(s_0)=f'(s_0)=0\},
\]
which has rank at most two and rank exactly two if the two evaluation
functionals are independent on $R$.  Retaining first-order curvature
requires the additional second-derivative evaluation $f''(s_0)$.
\end{lemma}
\begin{proof}
Uniqueness of the unperturbed maximizer gives a strict value gap
outside a small neighborhood of $s_0$, and negative curvature gives
strict concavity within that neighborhood.  Both properties persist
for small $\epsilon$, so the perturbed global maximizer is unique.
Writing $\delta=s_\epsilon-s_0$, the stationary equation gives
$-k\delta+\epsilon f'(s_0)+O(\epsilon^2+\delta^2)=0$, hence
$\delta=\epsilon f'(s_0)/k+O(\epsilon^2)$.
Taylor expansion at $s_0$ then produces
\[
 -\frac k2\delta^2+\epsilon f'(s_0)\delta
 =\epsilon^2\frac{f'(s_0)^2}{2k}+O(\epsilon^3).
\]
Thus the correction is the \emph{induced quadratic envelope}
\[
 \sup_{t\in\mathbb R}\{f'(s_0)t-kt^2/2\}
     =\frac{f'(s_0)^2}{2k}.
\]
The first-order value is $f(s_0)$, while the first-order
optimizer shift is $f'(s_0)/k$.  Their joint kernel is precisely
the displayed subspace, and no lower-rank linear carrier can retain
two independent linear functionals.  Differentiating
$h_\epsilon''(s_\epsilon)$ at $\epsilon=0$ gives
$f''(s_0)+h'''(s_0)f'(s_0)/k$, which in general requires
$f''(s_0)$ in addition to the first two evaluations.
\end{proof}

In the next section take $h=h_\beta$,
$\epsilon=1/p$, $f=-a_\beta$, and $g=b_\beta$.
The induced term is then
$[a_\beta'(s_\beta)]^2/(2[-h_\beta''(s_\beta)])$,
which is exactly the optimizer-displacement contribution in
$B(\beta)$ from~\eqref{eq:AB}.  The lemma is local for each
finite $\beta$; the \emph{uniformity} as $\beta\to0$ or
$\beta\to\infty$ still requires the separate estimates in
Theorem~\ref{thm:uniform}.  Profiles with identical first jets
can differ in their global maxima under large perturbations; no
unrestricted global value/optimizer completeness is claimed.

\subsection{A uniform finite-\texorpdfstring{$p$}{p} Gaussian expansion}\label{sec:uniform}
Pointwise convergence of envelopes does not by itself justify an
expansion of their \emph{maxima}: an optimizer could drift or become
flat.  The previous section rules out this obstruction by producing
a unique nondegenerate Gaussian peak.  Moreover the peak persists
uniformly after compactifying the scale $\beta\in(0,\infty)$,
including both limiting profiles $-\cos s$ and $1-\cos s$.

The coefficients below have a direct origin.  The powers $s^4$ and
$s^6$ arise from
\[
 \log\cos z=-\frac{z^2}{2}-\frac{z^4}{12}
                -\frac{z^6}{45}+O(z^8).
\]
The term involving $h_\beta''$ is the correction caused by moving
the maximizer, and is not part of the expansion at a fixed point.
This distinction is the reason for proving unique curvature first.

Set $\beta=q/\sqrt p$, $E_\beta(s)=\exp(-s^2/(2\beta^2))$,
and
\begin{align}
 a_\beta(s)&=E_\beta(s)\frac{s^4}{12\beta^4},\notag\\
 b_\beta(s)&=E_\beta(s)
   \left(\frac{s^8}{288\beta^8}-\frac{s^6}{45\beta^6}\right),\notag\\
 A(\beta)&=a_\beta(s_\beta),\quad
 B(\beta)=b_\beta(s_\beta)
             -\frac{a_\beta'(s_\beta)^2}{2h_\beta''(s_\beta)}.
 \label{eq:AB}
\end{align}
\begin{theorem}[Uniform Gaussian crossover]\label{thm:uniform}
There are absolute constants $p_0,C>0$ such that for
all $p\ge p_0$ and all $q>2$,
\begin{equation}\label{eq:globalexp}
 \CC(p,q)=F(\beta)-\frac{A(\beta)}p
        +\frac{B(\beta)}{p^2}+O(p^{-3}),
 \qquad\beta=\frac q{\sqrt p},
\end{equation}
where the $O$-constant is absolute, independent of $q$.
Uniformly over that same range,
\begin{equation}\label{eq:globalopt}
 s_{p,q}=s_\beta+
 \frac{a_\beta'(s_\beta)}{p h_\beta''(s_\beta)}
 +O(p^{-2}).
\end{equation}
For every $p>0,q>2$ one also has the global bound
\begin{equation}\label{eq:globalbound}
 0<F(q/\sqrt p)-\CC(p,q)\le\frac{2}{\E p}.
\end{equation}
\end{theorem}
\begin{proof}
We first establish a profile expansion uniform in
$\beta>2/\sqrt p$ in every fixed $C^j$ norm on
$I=[\pi/2,\pi]$:
\begin{equation}\label{eq:profexp}
 \cos^p(s/q)=E_\beta(s)-p^{-1}a_\beta(s)
                  +p^{-2}b_\beta(s)+O_{C^j(I)}(p^{-3}).
\end{equation}
Put $u=s/\beta$ and $z=u/\sqrt p=s/q<\pi/2$.
On $u\le p^{1/12}$ the Taylor expansion of
$p\log\cos(u/\sqrt p)$ is
\[
 -\frac{u^2}{2}-\frac{u^4}{12p}-\frac{u^6}{45p^2}
 +O(u^8/p^3).
\]
Exponentiation, with a fixed number of derivatives,
produces the two displayed coefficients; the remainder
is bounded by $p^{-3}\E^{-u^2/2}$ times a fixed
polynomial in $u$. Here and below $\E^{-u^2/2}$
means $\exp(-u^2/2)$.
On $u>p^{1/12}$ the Gaussian factor and its derivatives
are superpolynomially small, while for every fixed $j$,
\[
 \left|\frac{\dd^j}{\dd u^j}\cos^p(u/\sqrt p)\right|
 \le C_jp^{j/2}\cos^{p-j}(u/\sqrt p)
 \le C_jp^{j/2}\E^{-u^2/4}
\]
for large $p$ (take $p>2j$). Since $s\ge\pi/2$,
each $s$-derivative contributes a factor
$\beta^{-1}=u/s$, which is absorbed by the Gaussian
tail. This proves~\eqref{eq:profexp} in $C^j$ with
absolute constants.

In $C^3(I)$ the Gaussian family $h_\beta$ extends
continuously to $\beta=0$ and $\beta=\infty$ with
limit profiles $-\cos s$ and $1-\cos s$.
Theorem~\ref{thm:gauss} gives a unique, nondegenerate
optimizer for interior $\beta$, while both endpoint
profiles have a unique nondegenerate maximum at $s=\pi$.
The curvature $\kappa(\beta)=-h_\beta''(s_\beta)>0$
extends continuously to the compactified parameter interval,
with endpoint limits $\kappa(0)=\kappa(\infty)=1$.
Thus $\inf_{\beta>0}\kappa(\beta)>0$; compactness also
supplies a uniform local concavity neighborhood and a uniform
value gap outside that neighborhood.
For large $p$,~\eqref{eq:profexp} localizes the finite-$p$
optimizer within that neighborhood.  Both $s_{p,q}$ and $s_\beta$ are
interior critical points (Theorems~\ref{thm:unique} and~\ref{thm:gauss}),
so the endpoint maxima of the limiting profiles create no boundary case;
the mean-value theorem applied to $H'_{p,q}-h_\beta'=O(p^{-1})$ gives
$s_{p,q}-s_\beta=O(p^{-1})$.  The functions $a_\beta,b_\beta,h_\beta$
are bounded in $C^3(I)$ uniformly in $\beta$, because each
$s$-derivative contributes $\beta^{-1}=u/s\le2u/\pi$, absorbed by
$e^{-u^2/2}$.
Expansion of the stationary equation yields
\[
 s_{p,q}-s_\beta
 =\frac{a_\beta'(s_\beta)}{p h_\beta''(s_\beta)}
  +O(p^{-2}),
\]
and Taylor expansion at the maximizer yields
\[
 H_{p,q}(s_{p,q})=F(\beta)-\frac{a_\beta(s_\beta)}p
  +\frac1{p^2}\left(
       b_\beta(s_\beta)-\frac{a_\beta'(s_\beta)^2}
                                  {2h_\beta''(s_\beta)}\right)
  +O(p^{-3}),
\]
with constants uniform in $\beta$. This is
\eqref{eq:globalexp}--\eqref{eq:globalopt}.

Finally $\cos z\le\exp(-z^2/2)$ gives strict
pointwise domination. Put
$\phi(z)=-\log\cos z-z^2/2\ge0$.
For $0<z\le1$, $\phi''(z)=\tan^2z\le z^2\tan^2(1)$,
so $\phi(z)\le \tan^2(1)z^4/12$ and
\[
 0\le\E^{-pz^2/2}-\cos^pz
 \le p\phi(z)\E^{-pz^2/2}
 \le\frac{4\tan^2(1)}{3\E^2p}<\frac2{\E p}.
\]
For $z>1$, the difference is at most
$\E^{-p/2}\le2/(\E p)$.
The maximum difference between the corresponding
profiles cannot exceed their pointwise sup difference.
Strictness on the left follows by evaluating at the
finite-$p$ maximizer, where $z=s/q>0$.
\end{proof}

\begin{corollary}[Asymptotic inflection frequency]\label{cor:qinf}
As $p\to\infty$, $q_{\rm inf}(p)=\beta_{\rm inf}\sqrt p+O(p^{-1/2})$.
\end{corollary}
\begin{proof}
Let $J$ be a compact neighbourhood of $\beta_{\rm inf}$ and $q=\beta\sqrt p$,
$\beta\in J$.  In Theorem~\ref{thm:R13-curvature},
$\CC_{qq}=a_q\sin s\,L$ with $a_q<0$, $\sin s>0$ and
$L=1+k(s_{p,q})w_p(s_{p,q}/q)$, where $w_p(a)=1+a\cot a-(p-1)a\tan a$.
By~\eqref{eq:globalopt}, $s_{p,q}=s_\beta+O(p^{-1})$ uniformly on $J$, and
$w_p(s/q)=2-s^2/\beta^2+O(p^{-1})$.  Hence
$L(p,\beta\sqrt p)=1+k(s_\beta)\,w(v)+O(p^{-1})$ uniformly on $J$.
The right-hand factor has a simple zero at $\beta_{\rm inf}$ with positive
$\beta$-derivative (Theorem~\ref{thm:R142-gaussinflection}), so $L(p,\cdot)$
changes sign in $\bigl[(\beta_{\rm inf}-Cp^{-1})\sqrt p,(\beta_{\rm inf}+Cp^{-1})\sqrt p\bigr]$.
For $p\ge2$ the zero of $\CC_{qq}$ is unique (Theorem~\ref{thm:R13-curvature}),
so it is $q_{\rm inf}(p)$.
\end{proof}

The bound $2/(\E p)$ in~\eqref{eq:globalbound} is an explicit
\emph{nonsharp} global estimate, obtained by maximizing Gaussian
weighted polynomial errors.  No optimality claim is attached to its
coefficient.  Unlike the exact coefficients in~\eqref{eq:AB}, its
purpose is solely to control the entire parameter range.

\begin{proposition}[Sharp asymptotic Gaussian comparison]\label{prop:R142-sharp-gap}
The absolute Gaussian comparison has the exact first-order
worst-case asymptotic
\begin{equation}\label{eq:R142-sharp-gap}
 \lim_{p\to\infty}p\sup_{q>2}
   \bigl[F(q/\sqrt p)-\CC(p,q)\bigr]
 =\frac{4}{3\E^2}.
\end{equation}
The extremal scale is determined by the unique
$\beta_0>0$ for which $s_{\beta_0}=2\beta_0$.
The number $4/(3\E^2)$ is an \emph{asymptotic}
constant, not an asserted finite-$p$ upper bound.
\end{proposition}
\begin{proof}
For $0<z<\pi/2$ set
$D_p(z)=\exp(-pz^2/2)-\cos^p z\ge0$.
Writing $\phi(z)=-\log\cos z-z^2/2$, we have
$\phi(z)=z^4/12+O(z^6)$ as $z\downarrow0$ and
\[
 D_p(z)=\exp(-pz^2/2)\,[1-\exp(-p\phi(z))].
\]
If $y=\sqrt p\,z$ stays in a compact set, then
$pD_p(y/\sqrt p)\to y^4\exp(-y^2/2)/12$
uniformly.  This convergence controls the supremum:
for $z\le1$, $\phi(z)\le Cz^4$ yields
$0\le pD_p(z)\le Cy^4\exp(-y^2/2)$,
while for $z>1$ we have $pD_p(z)\le p\exp(-p/2)\to0$.
The right-hand side on $z\le1$ decays uniformly for
$y\to\infty$.  Consequently
\[
 \lim_{p\to\infty}p\sup_{0<z<\pi/2}D_p(z)
 =\max_{y\ge0}\frac{y^4}{12}\exp(-y^2/2)
 =\frac{4}{3\E^2},
\]
where the last maximum occurs at the natural contact $y=2$.
For every $q>2$, the difference between the two maxima
is bounded by the supremum of their pointwise difference,
so the above is an upper bound for the left-hand side of
\eqref{eq:R142-sharp-gap}.

For the matching lower bound, write
$v(\beta)=s_\beta/\beta$.  As established in the proof of
Theorem~\ref{thm:R142-gaussinflection},
$v'(\beta)=-u(s_\beta)/[\beta^2h_\beta''(s_\beta)]<0$.
As $\beta\downarrow0$, $v\to\infty$, while
$v\to0$ as $\beta\to\infty$.
Thus a unique $\beta_0$ satisfies $v(\beta_0)=2$.
At this fixed scale, the local contact expansion from
Lemma~\ref{lem:activejets} gives
\[
 F(\beta_0)-\CC(p,\beta_0\sqrt p)
 =\frac1p\,\frac{v(\beta_0)^4}{12}
     \exp[-v(\beta_0)^2/2]+O(p^{-2})
 =\frac{4}{3\E^2p}+O(p^{-2}).
\]
This gives the reverse inequality and proves the limit.
\end{proof}

\subsection{Three regimes and the quartic relative crossover}\label{sec:regimes}
An absolute estimate can remain small even when the quantity of
interest is exponentially smaller.  This happens for $\CC-1$ at
$q\ll\sqrt p$.  The natural variable for relative accuracy is not
$1/p$ but the difference of logarithmic envelopes at the endpoint
$s=\pi$: it measures how the quartic term of $\log\cos$ accumulates
under the large exponent $p$.

Put $\varepsilon=p/q^2=\beta^{-2}$. The global
expansion~\eqref{eq:globalexp} is an \emph{absolute}
statement; it is not a uniform relative expansion for
$\CC-1$, which may be exponentially small.
In particular, the quartic term $-z^4/12$ in $\log\cos z$
accumulates to order one when $p/q^4\asymp1$.  This is why the
relative scale is $q\asymp p^{1/4}$ rather than another arbitrary
power.

\begin{theorem}[Subcritical localization and quartic scale]\label{thm:quartic}
Suppose $p\to\infty$, $q>2$, $\varepsilon=p/q^2\to\infty$.
Let
\[
 a=\cos^p(\pi/q),\quad
 v=\frac pq\tan(\pi/q),\quad
 E=\exp(-\pi^2\varepsilon/2),\quad
 D=p\left[-\log\cos(\pi/q)-\frac{\pi^2}{2q^2}\right].
\]
Then, including sequences $q\downarrow2$,
\begin{align}
 \pi-s_{p,q}&=av(1+o(1)),\notag\\
 \CC(p,q)&=1+a+\tfrac12 a^2v^2(1+o(1)),\label{eq:subcrit}\\
 \pi-s_\beta&=\pi\varepsilon E(1+o(1)),\notag\\
 F(\beta)&=1+E+\tfrac12\pi^2\varepsilon^2 E^2(1+o(1)).\notag
\end{align}
In particular,
\begin{equation}\label{eq:ratio}
 \frac{\CC(p,q)-1}{F(q/\sqrt p)-1}
        =\E^{-D}(1+o(1)).
\end{equation}
If $\tau=p/q^4\to\tau_0\in[0,\infty)$, the ratio
tends to $\exp(-\pi^4\tau_0/12)$; if $\tau\to\infty$,
it tends to zero. Thus for integer pairs $d\ge m\ge3$
of equal parity with $m\sim c d^{1/4}$,
\[
 \frac{C_{d,m}-1}{F(m/\sqrt d)-1}
 \longrightarrow\exp\left(-\frac{\pi^4}{12c^4}\right).
\]
\end{theorem}
\begin{proof}
With $b(s)=\cos^p(s/q)$, the inequality
$\cos z\le\exp(-z^2/2)$ implies
$\sup_{s\in I}b(s)\le\exp(-\pi^2\varepsilon/8)\to0$;
hence $s_{p,q}\to\pi$. Direct differentiation yields
\[
 \sup_{s\in I}|b''(s)|
 \le(\varepsilon+\pi^2\varepsilon^2)
 \exp\left(-\frac{(p-2)\pi^2}{8q^2}\right)\to0.
\]
Also $H'_{p,q}(\pi)=-av$, so the mean-value theorem
applied to $H'$ between $s_{p,q}$ and $\pi$,
using $H''=-1+o(1)$ there, gives
$\pi-s_{p,q}=av(1+o(1))$.
Taylor expansion of the maximum value around $\pi$
adds $\tfrac12a^2v^2(1+o(1))$. The same argument for
$b(s)=\exp(-\varepsilon s^2/2)$ gives the Gaussian
formulas. Therefore the quotient of excesses is
$a/E$ times $1+o(1)$, proving~\eqref{eq:ratio}.

If $\tau$ has a finite limit and $\varepsilon\to\infty$,
then $q\to\infty$, and the analytic expansion
$-\log\cos z-z^2/2=z^4/12+O(z^6)$ yields
$D=(\pi^4/12)\tau+O(\tau/q^2)$.
If $\tau\to\infty$, the global lower bound
$-\log\cos z-z^2/2\ge z^4/12$ gives $D\to\infty$.
The comparison with mod-Gaussian residue
$\exp(-u^4/12)$ is discussed in~\cite{MeliotNikeghbali2015};
what is proved here is the transfer to the \emph{ratio of global
maximum excesses} via localization.
\end{proof}

\begin{theorem}[Uniform supercritical expansion]\label{thm:super}
Let $p\ge1$, $q>2$ and $\varepsilon=p/q^2\downarrow0$.
Put $k_2(p)=1/8-1/(12p)$ and
$k_3(p)=-1/48+1/(24p)-1/(45p^2)$.
Uniformly over all $p\ge1$,
\begin{align}
 \CC(p,q)={}&2-\frac{\pi^2}{2}\varepsilon
 +\left(\frac{\pi^2}{2}+\pi^4k_2(p)\right)\varepsilon^2\notag\\
 &+\left(-\frac{\pi^2}{2}-4\pi^4k_2(p)
                       +\pi^6k_3(p)\right)\varepsilon^3
   +O(\varepsilon^4),\label{eq:super}\\
 s_{p,q}={}&\pi-\pi\varepsilon
 +\left(\pi+4\pi^3k_2(p)\right)\varepsilon^2
 +O(\varepsilon^3).\label{eq:superopt}
\end{align}
\end{theorem}
\begin{proof}
Uniformly over $r=1/p\in[0,1]$ and $s\in I$,
\[
 \cos^p(s/q)=1-\frac{s^2}2\varepsilon
 +k_2(p)s^4\varepsilon^2+k_3(p)s^6\varepsilon^3
 +O(\varepsilon^4)
\]
with the required $s$-derivatives. The limiting
profile $1-\cos s$ has a unique nondegenerate
maximum at $\pi$. Solving the perturbed stationary
equation gives~\eqref{eq:superopt}; substituting into
the profile gives~\eqref{eq:super}. Compactness of
$r\in[0,1]$ supplies uniform remainder constants.
\end{proof}

\section{Inverse level corrections and the integer ladder}\label{sec:integer-ladder}
The level curves themselves can be expanded without differentiating
a large expression for the maximum twice.  The natural coordinate
is an \emph{inverse contact}: find the smallest frequency at which a
prescribed level is attained.  The only new mechanism is an
ordinary one-dimensional perturbation of a nondegenerate minimum.

\begin{theorem}[Third term of the inverse Gaussian level]\label{thm:R13-inversegauss}
Fix a compact $J\Subset(1,2)$.  For $c\in J$, let
$F(\beta_c)=c$ and let $s_c$ be its unique Gaussian contact.  Put
\[
 E_c=e^{-s_c^2/(2\beta_c^2)},\qquad
 K_c=\frac{E_c}{\beta_c^2}
       \left(1-\frac{s_c^2}{\beta_c^2}\right)-\cos s_c>0.
\]
Uniformly for $c\in J$ as $p\to\infty$,
\begin{align}\label{eq:R13-level-exp}
 \Lambda_p(c)={}&\beta_c\sqrt p
 +\frac{s_c^2}{12\beta_c\sqrt p}\\
 &+\frac1{p^{3/2}}\left[
   \frac{7s_c^4}{1440\beta_c^3}
   -\frac{E_cs_c^4}{72\beta_c^5K_c}\right]
 +O_J(p^{-5/2}).\notag
\end{align}
The coefficient is intrinsic to the Gaussian contact.  The
uniformity asserted here does \emph{not} include $c\to1$ or $c\to2$.
\end{theorem}
\begin{proof}
Let $s_0=\arccos(1-c)$ and $L(s)=-\log(c+\cos s)$ on
$(s_0,\pi]$.  Changing variables in the exact inverse-level
formula gives
\[
 \Lambda_p(c)=\min_{s_0<s\le\pi}
     \frac{s}{\arccos(e^{-L(s)/p})}.
\]
The inverse series of $-\log\cos z=z^2/2+z^4/12+z^6/45+O(z^8)$ is
\[
 \frac1{\arccos(e^{-x})}
 =\frac1{\sqrt{2x}}
     \left(1+\frac{x}6+\frac{7x^2}{360}+O(x^3)\right).
\]
Set $\varepsilon=p^{-1}$ and define
$ b_0(s)=s/\sqrt{2L(s)}$,
$ b_1(s)=b_0(s)L(s)/6$ and
$ b_2(s)=7b_0(s)L(s)^2/360$.
The leading $b_0$ has a unique nondegenerate minimum at $s_c$;
its stationarity $2L(s_c)=s_cL'(s_c)$ is exactly the Gaussian
contact equation.  Direct differentiation at that point yields
\[
 b_0(s_c)=\beta_c,\quad
 L(s_c)=\frac{s_c^2}{2\beta_c^2},\quad
 b_0''(s_c)=\frac{\beta_c^3K_c}{E_cs_c^2},\quad
 b_1'(s_c)=\frac{s_c}{6\beta_c}.
\]
For a perturbed nondegenerate minimum,
$\min(b_0+\varepsilon b_1+\varepsilon^2b_2)$ equals
\[
 b_0(s_c)+\varepsilon b_1(s_c)
 +\varepsilon^2\left(
 b_2(s_c)-\frac{b_1'(s_c)^2}{2b_0''(s_c)}
 \right)+O(\varepsilon^3).
\]
This follows by solving the stationarity equation to first
order and completing the square in the quadratic part.
Substitution gives~\eqref{eq:R13-level-exp}.
For $c\in J$ the Gaussian contacts remain in a compact
nondegenerate region; this makes the Taylor remainders and the
localization uniform.\end{proof}

\begin{proposition}[Three compatible corners of the inverse surface]\label{prop:R13-jointcorners}
The inverse-level frequency has the following analytic regimes;
their remainder statements are deliberately \emph{different}.
\begin{enumerate}
\item Fix $0<\zeta_0<1$.  Uniformly for
$0\le\zeta\le\zeta_0$, as $p\downarrow0$, put
$s_0=\arccos(-\zeta)$,
$q_0=2s_0/\pi$ and $S_0=\sqrt{1-\zeta^2}$.  Then
\begin{equation}\label{eq:R13-smallcorner}
 \Lambda_p(1+\zeta)=q_0+
 \frac{2p}{\pi S_0}
 \left[\log\frac1p+\log(q_0S_0)+1\right]
 +O_{\zeta_0}(p^2\log^2(1/p)),
\end{equation}
where at $\zeta=0$ the left-hand side means $q_c(p)$.
\item Uniformly over $p\ge1$, as $\delta\downarrow0$,
\begin{equation}\label{eq:R13-topcorner}
 \Lambda_p(2-\delta)=
 \pi\sqrt{\frac p{2\delta}}
 \left[1-\left(\frac1{\pi^2}+\frac14-
 \frac1{6p}\right)\delta+O(\delta^2)\right].
\end{equation}
\item If $p\to\infty$ and $\delta=c-1\downarrow0$
without a restriction on their relative speed, then
\begin{equation}\label{eq:R13-bottomcorner}
 \Lambda_p(1+\delta)
 \sim\frac\pi{\arccos(\delta^{1/p})}.
\end{equation}
\end{enumerate}
No single jointly uniform Taylor remainder over all
$p,c$ is asserted.
\end{proposition}
\begin{proof}
For the first regime write the contact as
$\theta=\pi/2-h$, $s=q\theta$, and
$E=\cos^p\theta=\sin^ph$.  A test angle $h=p$
bounds $q$ above by $q_0+O(p\log(1/p))$, whereas the
contact inequality gives $q\ge q_0$.  The stationary equation
$pE\tan\theta=q\sin s$ therefore yields, uniformly in the
stated compact range of $\zeta$,
\[
 h=\frac p{q_0S_0}[1+O(p\log(1/p))].
\]
Consequently
\[
 E=1-p\{\log(1/p)+\log(q_0S_0)\}
       +O(p^2\log^2(1/p)),
\]
$s=s_0+(1-E)/S_0+O((1-E)^2)$, and dividing by
$\theta=\pi/2-h$ gives~\eqref{eq:R13-smallcorner}.

For the upper corner set $\varepsilon=p/q^2$.  Around the
unique contact $s=\pi+O(\varepsilon)$, the cosine expansion is
uniform for $p\ge1$:
\[
 \cos^p(s/q)=1-\frac{\varepsilon s^2}{2}
 +\left(\frac18-\frac1{12p}\right)
      \varepsilon^2s^4+O(\varepsilon^3).
\]
The stationary equation gives $s=\pi-\pi\varepsilon+
O(\varepsilon^2)$, hence, with $\delta=2-\CC$,
\[
 \delta=\frac{\pi^2}{2}\varepsilon-
 \left(\frac{\pi^2}{2}+\frac{\pi^4}{8}
      -\frac{\pi^4}{12p}\right)\varepsilon^2
 +O(\varepsilon^3).
\]
Inverting this ordinary power series and using
$q=\sqrt{p/\varepsilon}$ proves~\eqref{eq:R13-topcorner}.

For the final regime the global Gaussian bound and the fact
$\CC=1+\delta\to1$ imply $q/\sqrt p\to0$.
The subcritical contact localization
(Theorem~\ref{thm:quartic}) gives
$\delta=\cos^p(\pi/q)[1+o(1)]$ along any such
sequence.  Thus with $y=\log(1/\delta)/p$,
\[
 -\log\cos(\pi/q)=y+o(p^{-1}).
\]
The inverse map $z\mapsto-\log\cos z$ is strictly
increasing.  Writing $z_0=\arccos(e^{-y})$ and using
$z\tan z\ge2(-\log\cos z)$ bounds the relative error
of $z$ by $o(1/\log(1/\delta))$.  Therefore
$q\sim\pi/z_0$, which is~\eqref{eq:R13-bottomcorner}.
\end{proof}

\paragraph{The integer ladder and the existing Lucas polynomial.}
For integers $d\ge m\ge3$ of the same parity, the value
$C_{d,m}=\CC(d,m)$ is already captured by the unique-contact
theorem.  The polynomial selecting the critical points,
\[
 L_{d,m}(x)
 =m(1+x)^{(d-m)/2}\mathcal U_m(2,1+x)-d,
\]
and its boundary value $L_{d,m}(0)=m^2-d$ belong to
the ladder proposition of~\cite{P09}.  Here $\mathcal U$ is the
Lucas polynomial convention of that article; the present new
information is the exact \emph{number} of first-wave roots.

\begin{proposition}[First-wave critical root count]\label{prop:R13-rootcount}
Let $d\ge m\ge3$ be integers with $d\equiv m\pmod2$.  On
\[
 0<x<\tan^2(\pi/m)
\]
the existing $L_{d,m}$ has exactly one simple positive root if
$d\le m^2$ and exactly two if $d>m^2$.  When $d=m^2$ the
polynomial also has the root $x=0$, which is \emph{not} an
interior positive root.  For $d>m^2$ the earlier positive root
corresponds to a strict local minimum before the first negative
cosine half-wave, while the later root is the unique global
maximum.  Neither the statement nor its proof counts any roots
\emph{outside} the first-wave interval.
\end{proposition}
\begin{proof}
For $t=s/m\in(0,\pi/m)$, the trigonometric Lucas identity
$\mathcal U_m(2,1+\tan^2t)=\sin(mt)/(\sin t\cos^{m-1}t)$
from~\cite{P09} yields
\[
 L_{d,m}(\tan^2(s/m))
 =d\,[R_{d,m}(s)^{-1}-1],\qquad 0<s<\pi.
\]
By Lemma~\ref{lem:R142-allwave}, its stationary
factor has precisely one simple zero when $d\le m^2$
and precisely two when $d>m^2$, with the positions
and types stated.  The substitution $s\mapsto\tan^2(s/m)$
is strictly increasing with nonzero derivative in $(0,\pi)$,
so the positive roots are simple as well.  The boundary
identity $L_{d,m}(0)=m^2-d$ is already in~\cite{P09}.
\end{proof}

\begin{corollary}[Shape of parity-matched integer ladders]
\label{cor:R142-discrete}
For all positive integers $d,m$ of the same parity with $m\ge3$,
let $C_{d,m}=\|T_m-x^d\|_\infty$.  This notation also
makes sense when $d<m$, beyond the original range
$d\ge m$.
\begin{enumerate}
\item At fixed $m$, the sequence in $d$ is strictly decreasing
and strictly convex:
\[
 C_{d+2,m}<C_{d,m},\qquad
 C_{d+4,m}-2C_{d+2,m}+C_{d,m}>0.
\]
\item At fixed $d$, $C_{d,m+2}>C_{d,m}$.  For $d=1$,
all second differences in $m$ are strictly negative.
For $d\ge2$ they are strictly positive when
$m+4\le q_{\rm inf}(d)$ and strictly negative when
$m\ge q_{\rm inf}(d)$.  No sign is claimed when the
interval $[m,m+4]$ straddles the inflection.
\end{enumerate}
\end{corollary}
\begin{proof}
Parity and Theorem~\ref{thm:unique} identify
$C_{d,m}=\CC(d,m)$ for all the stated indices.
The derivatives $\CC_p<0<\CC_q$ follow from
Corollary~\ref{cor:derivative}, and
$\CC_{pp}>0$ follows from the rank-one Hessian formula
in Theorem~\ref{thm:contact-hessian}.
A second difference of step two is the double integral
of the corresponding second derivative over $[0,2]^2$.
For $d=1\le p_{\rm c}$, and for $d\ge2>p_{\rm c}$,
the respective $q$-curvature signs are supplied by
Theorem~\ref{thm:R13-curvature}.  Strict inequalities
follow because each integration rectangle contains a
nonempty interval where the appropriate second derivative
has strict sign.
\end{proof}

\section{Scope, companion relations, and open questions}
The fixed-Chebyshev norm is governed by the competition between a
decreasing envelope and a cosine oscillation.  The first negative
half-wave is sufficient because moving left increases the envelope.
On that half-wave, comparing derivative magnitudes gives the
one-crossing lemma and hence a unique nondegenerate peak.  For smaller
frequencies, a tangent ray to the contact-angle graph selects the
exact level-one phase boundary.  These are two manifestations of the
same strategy: identify the unique contact before expanding its value.

The Gaussian limit keeps this contact mechanism, and its curvature
permits a uniform finite-parameter expansion of the \emph{maximum},
not merely of the profile at a preselected point.  The constant
$2/\E$ comes from the precise turning-point balance; $1/12$ comes
from the quartic coefficient of $\log\cos$; the phase threshold
$q=2$ comes from endpoint geometry.  Our global $2/(\E p)$ bound is convenient but nonsharp;
Proposition~\ref{prop:R142-sharp-gap} determines the asymptotically
sharp worst-case constant.  The pointwise coefficient is the maximum
of the familiar fourth-order Gaussian correction; the content here
is its sharp transfer to the \emph{difference of optimized norms}.

The relative quartic crossover is a transfer of a familiar
mod-Gaussian correction to an exact extremal-norm excess.  The
contact-curvature threshold and the first-wave root count arise from
new analytic comparisons, distinct from the P01 diagonal theorem and
the polynomial identity of P09.  We make
no claim to having discovered either the $\sqrt d$ or the
$d^{1/4}$ scale themselves.  The one-crossing principle is not universal for all decreasing
amplitudes; extending it to general envelopes lies outside the
scope of the present work.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}